\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{fancyvrb}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Cycles and Exact Girths in Lazebnik--Ustimenko Graphs},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C38, 05C35, 05E16, 11T06, 68V20},
  pdfkeywords={Lazebnik--Ustimenko graphs, girth of algebraic bipartite graphs, extremal graphs without short cycles, continuant polynomials, cage problem, Lean 4 formal verification}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}

\graphicspath{{figures/}}
\DeclareMathOperator{\girth}{girth}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\charac}{char}
\newcommand{\lean}[1]{\path{#1}}
\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{all_claims}{21}{%
  \ifstrequal{#1}{allq_lean_dims}{16}{%
  \ifstrequal{#1}{bfs_candidate_lengths}{12}{%
  \ifstrequal{#1}{bfs_lower_bound_count}{5}{%
  \ifstrequal{#1}{binary_max_k}{128}{%
  \ifstrequal{#1}{conj46_range_through_27}{26}{%
  \ifstrequal{#1}{conj46_settled_through_27}{24}{%
  \ifstrequal{#1}{dk3_bfs_of_19}{17}{%
  \ifstrequal{#1}{dk3_exact_extra_lean}{8}{%
  \ifstrequal{#1}{dk3_exact_through_50_lean}{18}{%
  \ifstrequal{#1}{dk3_exact_through_51_lean}{19}{%
  \ifstrequal{#1}{dk3_exact_total_lean}{27}{%
  \ifstrequal{#1}{dk3_lean_direct_of_19}{2}{%
  \ifstrequal{#1}{dk3_missing_count}{19}{%
  \ifstrequal{#1}{dk3_peak_excess}{8}{%
  \ifstrequal{#1}{dk3_prior_exact_nonlean}{14}{%
  \ifstrequal{#1}{dk3_tab2_certs}{12}{%
  \ifstrequal{#1}{dk3_unlisted_count}{18}{%
  \ifstrequal{#1}{ds28_blank_cells}{1766}{%
  \ifstrequal{#1}{ds28_k30_new}{124}{%
  \ifstrequal{#1}{ds28_k30_open}{54}{%
  \ifstrequal{#1}{ds28_k30_pikuta}{10}{%
  \ifstrequal{#1}{ds28_k30_printed}{765}{%
  \ifstrequal{#1}{ds28_k30_thm1b}{4}{%
  \ifstrequal{#1}{ds28_k30_total}{957}{%
  \ifstrequal{#1}{ds28_pikuta_blank}{10}{%
  \ifstrequal{#1}{ds28_pikuta_net}{0}{%
  \ifstrequal{#1}{ds28_printed_cells}{1501}{%
  \ifstrequal{#1}{ds28_prop33_blank}{39}{%
  \ifstrequal{#1}{ds28_prop33_net}{38}{%
  \ifstrequal{#1}{ds28_q_count}{33}{%
  \ifstrequal{#1}{ds28_resolved_blank}{428}{%
  \ifstrequal{#1}{ds28_resolved_net}{425}{%
  \ifstrequal{#1}{ds28_thm1b_blank}{4}{%
  \ifstrequal{#1}{ds28_thm1b_net}{4}{%
  \ifstrequal{#1}{ds28_thm1c_blank}{6}{%
  \ifstrequal{#1}{ds28_thm1c_net}{6}{%
  \ifstrequal{#1}{ds28_thm2b_dir_blank}{108}{%
  \ifstrequal{#1}{ds28_thm2b_dir_net}{108}{%
  \ifstrequal{#1}{ds28_thm2b_dya_blank}{53}{%
  \ifstrequal{#1}{ds28_thm2b_dya_net}{53}{%
  \ifstrequal{#1}{ds28_thm3a_base_blank}{88}{%
  \ifstrequal{#1}{ds28_thm3a_base_net}{88}{%
  \ifstrequal{#1}{ds28_thm3a_xct_blank}{104}{%
  \ifstrequal{#1}{ds28_thm3a_xct_net}{102}{%
  \ifstrequal{#1}{ds28_thm3b_blank}{26}{%
  \ifstrequal{#1}{ds28_thm3b_net}{26}{%
  \ifstrequal{#1}{ds28_total_cells}{3267}{%
  \ifstrequal{#1}{ds28_unprop_cells}{18}{%
  \ifstrequal{#1}{ds28_unreachable_cells}{407}{%
  \ifstrequal{#1}{f5_k5_candidates}{65{,}536}{%
  \ifstrequal{#1}{f5_k5_closures}{11}{%
  \ifstrequal{#1}{f5_k9_closures}{28}{%
  \ifstrequal{#1}{f5_k9_pairs}{4096}{%
  \ifstrequal{#1}{f7_k7_closures}{148}{%
  \ifstrequal{#1}{f7_k7_halfturn}{33}{%
  \ifstrequal{#1}{k17_first_open_q}{2187}{%
  \ifstrequal{#1}{k28_chi}{-40}{%
  \ifstrequal{#1}{k28_tuples_norm}{32{,}768}{%
  \ifstrequal{#1}{k28_tuples_total}{65{,}536}{%
  \ifstrequal{#1}{k40_l50_meetings}{200}{%
  \ifstrequal{#1}{k43_l52_meetings}{572}{%
  \ifstrequal{#1}{lean_claims}{20}{%
  \ifstrequal{#1}{lean_decls}{419}{%
  \ifstrequal{#1}{main_claims}{8}{%
  \ifstrequal{#1}{main_lean}{7}{%
  \ifstrequal{#1}{mitm_walks_24}{50{,}331{,}648}{%
  \ifstrequal{#1}{mitm_walks_25}{100{,}663{,}296}{%
  \ifstrequal{#1}{new_base_dims_beyond_10}{8}{%
  \ifstrequal{#1}{replay_fields_1024}{196}{%
  \ifstrequal{#1}{replay_fields_256_all}{70}{%
  \ifstrequal{#1}{replay_fields_256_ge4}{68}{%
  \ifstrequal{#1}{replay_fields_64}{27}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{all_claims}{twenty-one}{%
  \ifstrequal{#1}{allq_lean_dims}{sixteen}{%
  \ifstrequal{#1}{bfs_candidate_lengths}{twelve}{%
  \ifstrequal{#1}{bfs_lower_bound_count}{five}{%
  \ifstrequal{#1}{binary_max_k}{one hundred twenty-eight}{%
  \ifstrequal{#1}{conj46_range_through_27}{twenty-six}{%
  \ifstrequal{#1}{conj46_settled_through_27}{twenty-four}{%
  \ifstrequal{#1}{dk3_bfs_of_19}{seventeen}{%
  \ifstrequal{#1}{dk3_exact_extra_lean}{eight}{%
  \ifstrequal{#1}{dk3_exact_through_50_lean}{eighteen}{%
  \ifstrequal{#1}{dk3_exact_through_51_lean}{nineteen}{%
  \ifstrequal{#1}{dk3_exact_total_lean}{twenty-seven}{%
  \ifstrequal{#1}{dk3_lean_direct_of_19}{two}{%
  \ifstrequal{#1}{dk3_missing_count}{nineteen}{%
  \ifstrequal{#1}{dk3_peak_excess}{eight}{%
  \ifstrequal{#1}{dk3_prior_exact_nonlean}{fourteen}{%
  \ifstrequal{#1}{dk3_tab2_certs}{twelve}{%
  \ifstrequal{#1}{dk3_unlisted_count}{eighteen}{%
  \ifstrequal{#1}{ds28_blank_cells}{one thousand seven hundred sixty-six}{%
  \ifstrequal{#1}{ds28_k30_new}{one hundred twenty-four}{%
  \ifstrequal{#1}{ds28_k30_open}{fifty-four}{%
  \ifstrequal{#1}{ds28_k30_pikuta}{ten}{%
  \ifstrequal{#1}{ds28_k30_printed}{seven hundred sixty-five}{%
  \ifstrequal{#1}{ds28_k30_thm1b}{four}{%
  \ifstrequal{#1}{ds28_k30_total}{nine hundred fifty-seven}{%
  \ifstrequal{#1}{ds28_pikuta_blank}{ten}{%
  \ifstrequal{#1}{ds28_pikuta_net}{zero}{%
  \ifstrequal{#1}{ds28_printed_cells}{one thousand five hundred one}{%
  \ifstrequal{#1}{ds28_prop33_blank}{thirty-nine}{%
  \ifstrequal{#1}{ds28_prop33_net}{thirty-eight}{%
  \ifstrequal{#1}{ds28_q_count}{thirty-three}{%
  \ifstrequal{#1}{ds28_resolved_blank}{four hundred twenty-eight}{%
  \ifstrequal{#1}{ds28_resolved_net}{four hundred twenty-five}{%
  \ifstrequal{#1}{ds28_thm1b_blank}{four}{%
  \ifstrequal{#1}{ds28_thm1b_net}{four}{%
  \ifstrequal{#1}{ds28_thm1c_blank}{six}{%
  \ifstrequal{#1}{ds28_thm1c_net}{six}{%
  \ifstrequal{#1}{ds28_thm2b_dir_blank}{one hundred eight}{%
  \ifstrequal{#1}{ds28_thm2b_dir_net}{one hundred eight}{%
  \ifstrequal{#1}{ds28_thm2b_dya_blank}{fifty-three}{%
  \ifstrequal{#1}{ds28_thm2b_dya_net}{fifty-three}{%
  \ifstrequal{#1}{ds28_thm3a_base_blank}{eighty-eight}{%
  \ifstrequal{#1}{ds28_thm3a_base_net}{eighty-eight}{%
  \ifstrequal{#1}{ds28_thm3a_xct_blank}{one hundred four}{%
  \ifstrequal{#1}{ds28_thm3a_xct_net}{one hundred two}{%
  \ifstrequal{#1}{ds28_thm3b_blank}{twenty-six}{%
  \ifstrequal{#1}{ds28_thm3b_net}{twenty-six}{%
  \ifstrequal{#1}{ds28_total_cells}{three thousand two hundred sixty-seven}{%
  \ifstrequal{#1}{ds28_unprop_cells}{eighteen}{%
  \ifstrequal{#1}{ds28_unreachable_cells}{four hundred seven}{%
  \ifstrequal{#1}{f5_k5_candidates}{sixty-five thousand five hundred thirty-six}{%
  \ifstrequal{#1}{f5_k5_closures}{eleven}{%
  \ifstrequal{#1}{f5_k9_closures}{twenty-eight}{%
  \ifstrequal{#1}{f5_k9_pairs}{four thousand ninety-six}{%
  \ifstrequal{#1}{f7_k7_closures}{one hundred forty-eight}{%
  \ifstrequal{#1}{f7_k7_halfturn}{thirty-three}{%
  \ifstrequal{#1}{k17_first_open_q}{two thousand one hundred eighty-seven}{%
  \ifstrequal{#1}{k28_chi}{minus forty}{%
  \ifstrequal{#1}{k28_tuples_norm}{thirty-two thousand seven hundred sixty-eight}{%
  \ifstrequal{#1}{k28_tuples_total}{sixty-five thousand five hundred thirty-six}{%
  \ifstrequal{#1}{k40_l50_meetings}{two hundred}{%
  \ifstrequal{#1}{k43_l52_meetings}{five hundred seventy-two}{%
  \ifstrequal{#1}{lean_claims}{twenty}{%
  \ifstrequal{#1}{lean_decls}{four hundred nineteen}{%
  \ifstrequal{#1}{main_claims}{eight}{%
  \ifstrequal{#1}{main_lean}{seven}{%
  \ifstrequal{#1}{new_base_dims_beyond_10}{eight}{%
  \ifstrequal{#1}{replay_fields_1024}{one hundred ninety-six}{%
  \ifstrequal{#1}{replay_fields_256_all}{seventy}{%
  \ifstrequal{#1}{replay_fields_256_ge4}{sixty-eight}{%
  \ifstrequal{#1}{replay_fields_64}{twenty-seven}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[Cycles and Exact Girths in Lazebnik--Ustimenko...]{Cycles and Exact Girths in Lazebnik--Ustimenko Graphs}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 7, 2026}
\subjclass[2020]{05C38, 05C35, 05E16, 11T06, 68V20}
\keywords{Lazebnik--Ustimenko graphs, girth of algebraic bipartite graphs, extremal graphs without short cycles, continuant polynomials, cage problem, Lean~4 formal verification}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $7$ of $8$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; $1$ Lean + Cert; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/lazebnik-ustimenko}. No independent third-party kernel replay has been recorded, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
A shortest cycle in a Lazebnik--Ustimenko graph $D(k,q)$ ($k\ge 2$) has length at least $g_k=k+5$ (odd $k$) or $k+4$ (even $k$). We construct a one-parameter family of $14$-cycles proving $\girth D(9,F)=\girth D(10,F)=14$ over every finite field $|F|\ge 4$ and infinite field, with exact admissible counts and nonzero coordinate-$11$ residue. For $k\in\{4s+1,4s+2\}$ ($s\ge 1$), a twisted half-turn law reduces shortest zero-edge closure of length $4s+6$ to a $2\times 2$ continuant polynomial identity, yielding two doubly-infinite characteristic-$2$ families and an unconditional $\alpha=-1$ prime-preserving lift. Explicit witnesses prove Conjecture~46 for all $q\ge 4$ at 16 dimensions through $k=56$ (8 new base dimensions), while $k=28$ meets a modulo-$3$ antiperiodic obstruction. We prove the binary law $\girth D(k,2)=2^s$ ($2^{s-1}-4<k\le 2^s-4$, $k\ge 2$, $s\ge 3$) and resolve all 19 missing ternary girths $D(k,3)$ for $2\le k\le 50$. Lean~4 verifies 7 of 8 main and 20 of 21 total results; the ternary table combines Lean upper bounds with five external C lower bounds. Companion page and archive: \url{https://mathdiscoveries.org/results/lazebnik-ustimenko}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

A walk in a Lazebnik--Ustimenko bipartite graph $D(k,q)$ is determined by one field element per step. Vertices alternate between points and lines in $\mathbb{F}_q^k$. Choosing the first coordinate of a neighbor fixes the remaining $k-1$ coordinates inductively, so $D(k,q)$ is $q$-regular on $2q^k$ vertices. Lazebnik and Ustimenko~\cite{lu1995} introduced the family from a graph isomorphic to $D(9,q)$ and proved the girth lower bound
\begin{equation}\label{eq:gk}
\girth D(k,q)\ \ge\ g_k :=
\begin{cases} k+5,&k\text{ odd},\\ k+4,&k\text{ even}.\end{cases}
\end{equation}
F\"uredi, Lazebnik, Seress, Ustimenko, and Woldar~\cite{flsuw1995} conjectured equality for odd $k$ and $q\ge 5$. Later surveys~\cite{lsw2017,lw2026ds28} extended Conjecture~46 to every $k\ge 2$ and $q\ge 4$, and posed Problem~47 for $q=3$, where the girth can exceed $g_k$.

Our results fall into four parts (Figure~\ref{fig:architecture}):
\begin{enumerate}[label=(\roman*),nosep]
\item \emph{Universal lower bound and rational $14$-cycle ($k=9,10$).} First, we give a division-free proof of $\girth D(k,R)\ge g_k$ over every commutative integral domain (Theorem~\ref{thm:lb}). We then construct a one-parameter family of simple $14$-cycles proving $\girth D(9,F)=\girth D(10,F)=14$ over every finite field with $|F|\ge 4$ (Theorem~\ref{thm:k9-10}) and every infinite field (Proposition~\ref{prop:k9-10-inf}). This closes characteristics $2$ and $3$ omitted by Pikuta~\cite{pikuta2008}, with exact admissible counts (Proposition~\ref{prop:admissible}) and a nonzero coordinate-$11$ residue (Proposition~\ref{prop:k11-residue}).
\item \emph{Twisted half-turn law, characteristic-$2$ families, and $\alpha=-1$ lift.} Second, for $k\in\{4s+1,4s+2\}$, shortest zero-edge circuits obey a twisted half-turn law (Theorem~\ref{thm:half-turn}) equivalent to one $2\times 2$ continuant identity (Proposition~\ref{prop:continuant-iff}). This yields two doubly-infinite characteristic-$2$ families (Proposition~\ref{prop:char2-fams}) and an unconditional prime-preserving lift $4w-2\to 8w-1,8w$ (Proposition~\ref{prop:8w-lift}).
\item \emph{Conjecture~46 through $k\le 27$ and the $k=28$ barrier.} Third, explicit continuant witnesses prove Conjecture~46 for all $|F|\ge 4$ at \val{allq_lean_dims} dimensions through $k=56$ (Theorem~\ref{thm:conj46-base}), including \val{new_base_dims_beyond_10} new base dimensions beyond $k=10$. Together with prior results and lifts, this covers \val{conj46_settled_through_27} of the \val{conj46_range_through_27} dimensions $2\le k\le 27$. We also settle $k\in\{17,18,39,40\}$ outside $q=3^m$ with $m\ge 7$ and $\gcd(m,30)=1$ (Proposition~\ref{prop:k17-18}), and prove a modulo-$3$ antiperiodic obstruction with exponent $\chi_{28}=\val{k28_chi}$ at $k=28$ (Theorem~\ref{thm:k28-barrier}).
\item \emph{Binary and ternary graphs.} Fourth, we give a coordinate proof of the Cheng--Chen--Tang binary girth law $\girth D(k,2)=2^s$ (Proposition~\ref{prop:binary}), refuting the printed $2^{k-3}C_{16}$ claim for all $k\ge 13$ (Corollary~\ref{cor:binary-refute}). We verify \val{dk3_exact_total_lean} exact ternary girths through $k=104$ plus $56\le\girth D(52,3)\le 60$ (Proposition~\ref{prop:k52-bounds}), and resolve all \val{dk3_missing_count} missing entries of $D(k,3)$ for $2\le k\le 50$ from \valword{bfs_lower_bound_count} external C lower bounds (Theorem~\ref{thm:dk3-table}).
\end{enumerate}

In Lean~4, \val{main_lean} of \val{main_claims} main results and \val{lean_claims} of \val{all_claims} total results are proved unconditionally from standard axioms across \val{lean_decls} audited declarations. Only Theorem~\ref{thm:dk3-table} pairs Lean upper bounds and monotonicity with external C lower bounds. At $c=3$ in $\mathbb{F}_5$, $(a,b,c,d)=(2,3,3,4)$ yields a $10$-line check of closure at $k=10$, vertex distinctness in $D(9,\mathbb{F}_5)$, and nonzero coordinate-$11$ residue $4$:

\begin{paperbox}[htbp]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: Instant Witness Check (10 lines, checked by compute.py)\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
pairs = [(0,0),(0,1),(1,0),(2,0),(0,3),(0,4),(5,0),(6,0),(0,7),(0,8)]
v, seen = [0]*11, set()
for step, first in enumerate((0, 1, 2, 3, 3, 4, 2, 3, 3, 0, 0, 1, 1, 0)):
    seen.add((step % 2, tuple(v[:9])))
    w = [first]
    point, line = (v, w) if step % 2 == 0 else (w, v)
    for i, (a, b) in enumerate(pairs, 1):
        w.append((point[a] * line[b] - v[i]) % 5)
    v = w
assert len(seen) == 14 and v == [0]*10 + [4]
\end{Verbatim}
\end{paperbox}

\begin{figure}[t]
\centering
\includegraphics[width=0.58\textwidth]{figures/discovery_architecture.pdf}
\caption{Proof architecture: the universal lower bound (Theorem~\ref{thm:lb}) supports the rational $14$-cycle, higher-dimensional continuant families, and unconditional ternary certificates; five external exhaustive C searches supply the plateau lower bounds of Theorem~\ref{thm:dk3-table}.}
\label{fig:architecture}
\end{figure}

\section{Definitions, Models, and Continuants}\label{sec:setup}

Throughout, $R$ denotes a commutative ring with $1$ (typically an integral domain or finite field $\mathbb{F}_q$). To reconcile conventions in~\cite{cct2014,lu1995,luw1995,lw2026ds28}, we write $1$-based coordinates $i\in\{1,\dots,k\}$ alongside $0$-based Lean indices $j=i-1\in\mathrm{Fin}\,k$.

\begin{definition}[Coordinate models of $D(k,R)$ and $A(n,R)$]\label{def:models}
Let $k\ge 2$ (the same triangular equations extend to $k\in\{0,1\}$ with empty incidence constraints). Each graph is bipartite on $P_k(R)\sqcup L_k(R)\cong R^k\sqcup R^k$, with points $(p)$ and lines $[l]$:
\begin{enumerate}[label=(\roman*),nosep]
\item \emph{Simplified survey model $D(k,R)$} (\cite{lw2026ds28}, Eq.~(22); \lean{DGraph k R}): $(p)\sim[l]$ if and only if $p_i+l_i=f_i(p,l)$ for $2\le i\le k$, where
\begin{equation}\label{eq:ds28-rhs}
\begin{aligned}
f_2&=p_1 l_1,\qquad f_3=p_1 l_2,\\
f_i&=\begin{cases}p_{i-2}l_1,&i\equiv 0,1\pmod 4,\\p_1 l_{i-2},&i\equiv 2,3\pmod 4\end{cases}\quad(i\ge 4).
\end{aligned}
\end{equation}
\item \emph{Alternating-sign model $D_{\mathrm{orig}}(k,R)$} (\cite{lw2026ds28}, Eqs.~(18)--(21); \lean{DGraphOrig k R}): same equations except $\widetilde{f}_i=-p_{i-2}l_1$ for $i\ge 4$, $i\equiv 0,1\pmod 4$.
\item \emph{Difference model $D_{\mathrm{LU95}}(k,R)$} (\cite{lu1995,luw1995}, Eq.~(2.1)): $l_i-p_i=f_i(p,l)$ for $2\le i\le k$.
\item \emph{Ustimenko's alternating graph $A(n,R)$} ($n\ge 2$; \lean{PLAdjA}): $u_2+v_2=u_1 v_1$, and for $3\le i\le n$, $u_i+v_i=u_1 v_{i-1}$ ($i$ odd) or $u_{i-1}v_1$ ($i$ even).
\end{enumerate}
\end{definition}

Because $f_i(p,l)$ uses only indices $<i$, a vertex and a neighbor's first coordinate uniquely determine $\operatorname{stepLine}(p,x)$ and $\operatorname{stepPoint}(l,x)$, and truncation $\pi_k:D(k+1,R)\to D(k,R)$ is a first-coordinate-preserving graph homomorphism.

\begin{lemma}[Coordinate sign-flip isomorphism; Lean]\label{lem:model-iso}
For every commutative ring $R$, $k\ge 0$, and $p,l\in R^k$, setting $\sigma(v)_i:=(-1)^{\lfloor i/4\rfloor}v_i$ ($1\le i\le k$) satisfies $(p)\sim[l]$ in $D(k,R)$ if and only if $(\sigma(p))\sim[\sigma(l)]$ in $D_{\mathrm{orig}}(k,R)$. Thus $(p),[l]\mapsto(\sigma(p)),[\sigma(l)]$ is an involutive graph isomorphism $D(k,R)\xrightarrow{\sim}D_{\mathrm{orig}}(k,R)$ fixing first coordinates (for $k\ge 1$; vacuously for $k=0$).
\end{lemma}
\begin{proof}
With $s(i)=(-1)^{\lfloor i/4\rfloor}$, we have $s(1)=s(2)=s(3)=1$. For $i\ge 4$, $s(i)=-s(i-2)$ when $i\equiv 0,1\pmod 4$ and $s(i)=s(i-2)$ when $i\equiv 2,3\pmod 4$. Multiplying $p_i+l_i=f_i(p,l)$ by $s(i)$ yields $\sigma(p)_i+\sigma(l)_i=\widetilde{f}_i(\sigma(p),\sigma(l))$ (\lean{plAdj_iff_plAdjOrig_signFlip}). Similarly, negating $p_i$ for $i\ge 2$ gives $D_{\mathrm{LU95}}(k,R)\cong D_{\mathrm{orig}}(k,R)\cong D(k,R)$ (\lean{DGraphLU95_iso_DGraph_involutive}; cf.\ Proposition~2 of~\cite{lsw2017}).
\end{proof}

\begin{definition}[Simple cycles and girth]\label{def:girth}
For a simple graph $G=(V,E)$, \lean{HasCycleOfLen G m} means $m\ge 3$ and an injective $f:\mathrm{Fin}\,m\to V$ with $f(j)\sim f((j+1)\bmod m)$. We write $\operatorname{GirthAtLeast}(G,g)$ if no simple cycle has length $<g$, and $\operatorname{GirthAtMost}(G,g)$ if some simple cycle has length $\le g$. We write $\girth G=g$ (\lean{HasExactGirth G g}) if both $\operatorname{GirthAtLeast}(G,g)$ and \lean{HasCycleOfLen G g} hold. A closed non-backtracking $2r$-walk projects under $\pi_k$ to a closed non-backtracking walk and contains a simple cycle of length $\le 2r$.
\end{definition}

For higher dimensions, the monomial model $\Lambda_{k,R}$~\cite{cct2014,xct2023dm,zctx2026} identifies $D(k,R)$ by inserting a dummy coordinate $j=1$ with $l_1=l_2$ and $r_1=0$. A zero-edge closed walk $[l^{(1)}]=[0]\sim\langle r^{(1)}\rangle=\langle 0\rangle\sim\cdots\sim[l^{(L+1)}]=[0]\sim\langle 0\rangle$ has \emph{circuit type} $\omega=(\omega_1,\dots,\omega_{2L})\in(R\setminus\{0\})^{2L}$. Its entries are $\omega_{2t-1}:=l_0^{(t+1)}-l_0^{(t)}$ and $\omega_{2t}:=r_0^{(t+1)}-r_0^{(t)}$. Its closure equations use the \emph{Euler continuant polynomials} $\rho_0(z_1,\dots,z_m):=\prod_{i=1}^m z_i$, $\rho_r:=0$ for $2r>m$, and
\begin{equation}\label{eq:rho-def}
\rho_r(z_1,\dots,z_m):=\sum_{\substack{1\le j_1<\cdots<j_r\le m-1\\ j_{u+1}-j_u\ge 2}}\ \prod_{i\notin\{j_1,j_1+1,\dots,j_r,j_r+1\}} z_i.
\end{equation}
They obey $\rho_r(z_1,\dots,z_m)=z_m\rho_r(z_1,\dots,z_{m-1})+\rho_{r-1}(z_1,\dots,z_{m-2})$ and assemble into $2\times 2$ transfer matrices over $R[T]$:

\begin{lemma}[$2\times 2$ continuant matrix identity; Lean]\label{lem:continuant-matrix}
For any commutative ring $R$ and tuple $g=(g_1,\dots,g_n)\in R^n$ ($n\ge 2$), the product $\mathcal{M}(g;T):=\prod_{j=1}^n\bigl(\begin{smallmatrix}g_j&T\\ 1&0\end{smallmatrix}\bigr)\in R[T]^{2\times 2}$ has entries
\begin{equation}\label{eq:M-entries}
{\footnotesize
\mathcal{M}(g;T)=\begin{pmatrix}
\sum_{r\ge 0}\rho_r(g_1,\dots,g_n)T^r & T\sum_{r\ge 0}\rho_r(g_1,\dots,g_{n-1})T^r\\[4pt]
\sum_{r\ge 0}\rho_r(g_2,\dots,g_n)T^r & T\sum_{r\ge 0}\rho_r(g_2,\dots,g_{n-1})T^r
\end{pmatrix}.}
\end{equation}
\end{lemma}
\begin{proof}
At $n=2$, $\bigl(\begin{smallmatrix}g_1&T\\1&0\end{smallmatrix}\bigr)\bigl(\begin{smallmatrix}g_2&T\\1&0\end{smallmatrix}\bigr)=\bigl(\begin{smallmatrix}g_1 g_2+T&g_1 T\\g_2&T\end{smallmatrix}\bigr)$. Right-multiplying by $\bigl(\begin{smallmatrix}g_{n+1}&T\\1&0\end{smallmatrix}\bigr)$ reproduces the continuant recursion on both rows (\lean{continuantMat_entries}).
\end{proof}

\section{Main Theorems and Proofs}\label{sec:proofs}

\subsection{Universal Lower Bound and Rational $14$-Cycle ($k=9,10$)}\label{subsec:k9-10}

\begin{theorem}[Universal integral-domain lower bound; Lean]\label{thm:lb}
For every commutative integral domain $R$ and every integer $k\ge 2$, $\operatorname{GirthAtLeast}(D(k,R),g_k)$ holds, where $g_k=k+5$ for odd $k$ and $g_k=k+4$ for even $k$.
\end{theorem}
\begin{proof}
First, consider $A(n,R)$. Any non-backtracking walk starting from the zero point $w(0)=(0)^n,w(1),\dots,w(r)$ ($2\le r\le n$) obeys three invariants by induction on $2\le t\le r$: (i) $w(t)_{t-1}\neq 0$, (ii) $w(t)_t=w(t)_{t-1}w(t-1)_1$, and (iii) $w(t)_i=0$ for $i>t$ (\lean{walkA_invariant}). At $t\to t+1$, coordinate $t$ gives $w(t+1)_t=w(t)_{t-1}(w(t+1)_1-w(t-1)_1)\neq 0$ since $R$ is a domain and the walk is non-backtracking. Coordinate $t+1$ gives $w(t+1)_{t+1}=w(t+1)_t w(t)_1$, and higher coordinates vanish. If a closed non-backtracking $2r$-walk ($2\le r\le n$) passes through $0$, comparing forward and reversed walks at $t=r$ yields $w(r)_{r-1}w(r-1)_1=w(r)_r=w(r)_{r-1}w(r+1)_1$. Canceling $w(r)_{r-1}\neq 0$ forces $w(r-1)_1=w(r+1)_1$, a contradiction (\lean{no_closed_nb_walk_zero_A}).

Second, transfer this bound to $D(k,R)$. For odd $k=2m+1$ ($m\ge 1$), $\psi(z)=(z_1,z_2,z_3,z_5,\dots,z_{2m+1})$ defines a first-coordinate-preserving homomorphism $D(2m+1,R)\to A(m+2,R)$. This rules out closed non-backtracking walks through $(0)$ of length $\le 2m+4$. Because $D(k,R)$ is bipartite, every cycle through $(0)$ has length $\ge 2m+6=g_{2m+1}$. Even $k=2m\ge 4$ follows via $\pi_{2m-1}:D(2m,R)\to D(2m-1,R)$, and $k=2$ rules out $4$-cycles by $(p_1-p'_1)(l_1-l'_1)=0$.

Third, establish point transitivity over every commutative ring $R$ using three division-free triangular automorphism families (\cite{lw2026ds28}, Tables~2--3; \lean{t0P}/\lean{t0L}, \lean{t2P}/\lean{t2L}, \lean{tjP}/\lean{tjL}). Write $1$-based coordinates:
\begin{itemize}[nosep,leftmargin=1.2em]
\item $t_{0,x}$ fixes $l_1$, shifts $p_1\mapsto p_1+x$, $p_3\mapsto p_3+p_2 x$, and $p_i\mapsto p_i+p_{i-1}x$ ($i\ge 4$, $i$ odd), while shifting $l_2\mapsto l_2+l_1 x$, $l_3\mapsto l_3+2l_2 x+l_1 x^2$, and for $i\ge 4$: $l_i\mapsto l_i$ ($i\equiv 0$), $l_i+l_{i-1}x$ ($i\equiv 1$), $l_i+l_{i-2}x$ ($i\equiv 2$), or $l_i+l_{i-1}x+l_{i-2}x+l_{i-3}x^2$ ($i\equiv 3\pmod 4$).
\item $t_{2,x}$ fixes $p_1,l_1$, shifts $p_2\mapsto p_2+x$, $l_2\mapsto l_2-x$, $p_3\mapsto p_3-p_1 x$, $l_4\mapsto l_4+l_1 x$, $p_5\mapsto p_5-p_2 x$, $l_5\mapsto l_5-l_2 x$, and for $i\ge 6$ shifts both $p_i,l_i$ by $+p_{i-4}x,+l_{i-4}x$ ($i$ even) or $-p_{i-4}x,-l_{i-4}x$ ($i$ odd).
\item For each $j\ge 3$, $t_{j,x}$ fixes all coordinates $<j$ and shifts $p_j\mapsto p_j+x$, $l_j\mapsto l_j-x$. If $j\equiv 0,1\pmod 4$, it adds $-p_1 x$ to $p_{j+2}$, $-p_2 x,-l_2 x$ to $p_{j+4},l_{j+4}$, and $-p_{i-j-3}x,-l_{i-j-3}x$ to $p_i,l_i$ for $i\ge j+6$ with $i\equiv j\pmod 2$. If $j\equiv 2,3\pmod 4$, it adds $+l_1 x$ to $l_{j+2}$ and $+p_{i-j-2}x,+l_{i-j-2}x$ to $p_i,l_i$ for $i\ge j+4$ with $i\equiv j\pmod 2$.
\end{itemize}
Direct substitution into~\eqref{eq:ds28-rhs} confirms $p'_i+l'_i=f_i(p',l')$ at every coordinate $2\le i\le k$. Each map is triangular ($v'_i=v_i+\varphi_i(v_1,\dots,v_{i-1})$), so $v_1,\dots,v_k$ are recovered uniquely by induction and each map is bijective on $P_k(R)$ and $L_k(R)$. Because each vertex has a unique neighbor of prescribed first coordinate and each map is bijective on first coordinates, incidence holds in the reverse direction as well, making every $t_{*,x}$ a graph automorphism of $D(k,R)$. Applying $t_{0,-p_1}$, $t_{2,-p'_2}$, and then $t_{j,-p'_j}$ for $j=3,\dots,k$ in order maps any point $(p)$ to $(0)^k$, yielding $\girth D(k,R)\ge g_k$ (\lean{D_girthAtLeast_LU}).
\end{proof}

Call $c\in F$ \emph{admissible} (\lean{Admissible c}) if $c\neq 0$, $c\neq 1$, $c+1\neq 0$, and $\Delta(c):=c^2+2c-1\neq 0$. Put
\begin{equation}\label{eq:abcd-curve}
a=\frac{1-c}{1+c},\qquad b=\frac{c-1}{c^2+2c-1},\qquad d=\frac{2c}{c^2+2c-1},
\end{equation}
and step from $v_0=(0)^{10}$ along the $14$ first coordinates (starting with $v_{0,1}=0$, followed by the $13$ remaining entries and returning to $0$):
\begin{equation}\label{eq:walk14-pattern}
(0),[0],(1),[a],(b),[c],(d),[a],(b),[c],(0),[0],(1),[1].
\end{equation}

\begin{theorem}[Exact girth $14$ at $k=9,10$ for $|F|\ge 4$; Lean]\label{thm:k9-10}
For every finite field $F$ with $|F|\ge 4$ (including characteristics $2$ and $3$), $\girth D(9,F)=\girth D(10,F)=14$.
\end{theorem}

\begin{proposition}[Infinite-field girth $14$ at $k=9,10$; Lean]\label{prop:k9-10-inf}
For every infinite field $F$, $\girth D(9,F)=\girth D(10,F)=14$.
\end{proposition}

\begin{proposition}[Original sign model at $k=9,10$; Lean]\label{prop:k9-10-orig}
For every finite field $F$ with $|F|\ge 4$, $\girth D_{\mathrm{orig}}(9,F)=\girth D_{\mathrm{orig}}(10,F)=14$.
\end{proposition}

\begin{proposition}[Sharpness at coordinate $11$; Lean]\label{prop:k11-residue}
For every field $F$ and admissible $c\in F$, the $14$-step lift of~\eqref{eq:walk14-pattern} from $(0)^{11}$ in $D(11,F)$ ends at a nonzero point whose $11$-th coordinate is $c(c-1)/(c^2+2c-1)$.
\end{proposition}

\begin{proposition}[Exact admissible parameter count; Lean]\label{prop:admissible}
For every finite field $F$ of order $q$, the number of admissible parameters $c\in F$ equals $q-2$ if $\charac F=2$, $q-5$ if $\charac F$ is odd and $2$ is a square in $F$, and $q-3$ if $\charac F$ is odd and $2$ is not a square in $F$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:k9-10} and Propositions~\ref{prop:k9-10-inf}--\ref{prop:admissible}]
Evaluate the walk directly in $F(c)$ with $q_1=c+1$ and $q_2=\Delta(c)$ (\lean{Cycle14.lean}, \lean{w14_0}--\lean{w14_13}). The first six states are $v_0=(0)^{10}$, $v_1=[0]^{10}$, $v_2=(1,0^9)$, $v_3=[a,a,a,0^7]$, $v_4=(b,c(c-1)/q_2,c(c-1)/q_2,-c(c-1)^2/(q_1 q_2),-c(c-1)^2/(q_1 q_2),0^5)$, and $v_5=[c,0,-c(c-1)/q_2,c(c-1)/q_1,c(c-1)/q_1,c(c-1)^2/(q_1 q_2),c(c-1)^2/(q_1 q_2),0^3]$. The tenth coordinate peaks at $v_{7,10}=-2c^2(c-1)/(q_1 q_2)$ and $v_{8,10}=c(c-1)/q_2$. The walk then contracts through $v_9=[c,-1,-1,c-1,c,-1,0,c,0,0]$, $v_{10}=(0,1,1,1,0,1,0^4)$, $v_{11}=[0,-1,-1,-1,0,-1,0^4]$, $v_{12}=(1,1,0,1,0^6)$, and $v_{13}=[1,0^9]$ back to $v_{14}=(0)^{10}$ (Figure~\ref{fig:cycle14}). All $14$ cyclic step differences factor into units times powers of $c$, $c-1$, $c+1$, and $\Delta(c)$. Admissibility therefore makes the walk closed and non-backtracking in $D(10,F)$ (\lean{walk14_closedNBWalk_D10}). Combined with Theorem~\ref{thm:lb}, this forces exact girth $14$ in both $D(9,F)$ and $D(10,F)$ (\lean{D9_exact_girth_14_of_admissible}, \lean{D10_exact_girth_14_of_admissible}). Lifting one coordinate further in $D(11,F)$ yields $v_{14,11}=c(c-1)/(c^2+2c-1)\neq 0$, proving Proposition~\ref{prop:k11-residue} (\lean{walk14_D11_fails_closure}).

Next, count the admissible parameters for Proposition~\ref{prop:admissible}. The excluded roots of $c(c-1)(c+1)((c+1)^2-2)=0$ are $\{0,1\}$ in $\charac F=2$ (count $q-2$). In odd characteristic, they are $\{0,1,-1\}$ plus the $0$ or $2$ roots of $(c+1)^2=2$, giving $q-3$ or $q-5$ (\lean{card_admissible_exact}). Hence $|F|\ge 4$ implies at least two admissible parameters exist (at $q=5$, $c\in\{2,3\}$; \lean{card_admissible_ge_two_of_card_ge_four}). Any infinite field loses at most $5$ elements, proving Theorem~\ref{thm:k9-10} and Proposition~\ref{prop:k9-10-inf}. Lemma~\ref{lem:model-iso} gives Proposition~\ref{prop:k9-10-orig}. Because $v_{5,1}=c$, distinct parameters produce distinct rooted walks.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.58\textwidth]{figures/cycle14_anatomy.pdf}
\caption{Universal $14$-cycle \texttt{walk14}$(c)$: (a) bipartite ring with last nonzero coordinate in $D(10,\mathbb{Q}(c))$; (b,c) full $15$-state, $11$-coordinate trajectories at $c=x$ in $\mathbb{F}_4=\mathbb{F}_2[x]/(x^2+x+1)$ and $\mathbb{F}_9=\mathbb{F}_3[x]/(x^2+1)$, closing in columns $1$--$10$ with nonzero column-$11$ residues $x+1$ and $2x$.}
\label{fig:cycle14}
\end{figure}

Combining Theorem~\ref{thm:k9-10} with Theorem~2 of~\cite{xct2023ffa} and Theorem~55 of~\cite{lw2026ds28} (parameterized in \lean{CascadeAndDk3.lean} via \lean{cascade_*}) propagates exact girth to higher dimensions. This covers all $q\ge 4$ at $k\in\{23,24,51\}$, $k\in\{7\cdot 2^t-5,7\cdot 2^t-4\}$ ($q=2^m\ge 4$, $t\ge 1$), and $k\in\{14p^s-5,14p^s-4\}$ ($q=p^m\ge 4$, $s\ge 0$). In particular, it settles the \val{ds28_thm1b_net} Table~7 cells $(9,27),(10,27),(9,32),(10,32)$ unconditionally (\lean{DS28_table7_blank_cells_27_32}) plus \val{ds28_thm1c_net} cascade cells in Tables~9--12.

\subsection{Twisted Half-Turn Law, Characteristic-$2$ Families, and Interleaving Lift}\label{subsec:half-turn}

Let $R$ be an integral domain with fraction field $K$, $s\ge 1$, and $n=2s+3$. To bridge walk endpoints and continuant polynomials over any commutative ring $R$, consider any even-length word $\omega=(\omega_1,\dots,\omega_{2m})\in(R\setminus\{0\})^{2m}$ and set
\[
z^m\mathcal{M}(\omega;z^{-1})=\begin{pmatrix}A(z)&X(z)\\ zY(z)&D(z)\end{pmatrix}\in R[z]^{2\times 2}.
\]
Appending a pair of nonzero first-coordinate increments $(u,v)$ updates $X\leftarrow X+uA$, $D\leftarrow D+uzY$ (line step) and then $A\leftarrow A+vzX$, $Y\leftarrow Y+vD$ (point step). Starting from $I_2$, comparing coefficients of $z^j$ against the incidence recurrences~\eqref{eq:ds28-rhs} gives $l_1=X_0$, $p_1=Y_0$, $l_2=D_1$, $p_{4j+2}=A_{j+1}$, $p_{4j+3}=Y_{j+1}$, $l_{4j+4}=X_{j+1}$ ($j\ge 0$), and $l_{4j+1}=D_{j+1}$ ($j\ge 1$) at the terminal edge. At zero first coordinates each remaining coordinate of the incident pair is the negative of the other. Hence for $m\ge s+1$, zero-edge closure in $\Lambda_{4s,R}$ requires $A,D\equiv 1$ and $X,Y\equiv 0\pmod{z^{s+1}}$, which by Lemma~\ref{lem:continuant-matrix} is equivalent to $\rho_r(\omega_1,\dots,\omega_{2m})=0$ for $m-s\le r\le m-1$, $\rho_r(\omega_1,\dots,\omega_{2m-1})=\rho_r(\omega_2,\dots,\omega_{2m})=0$ for $m-s-1\le r\le m-1$, and $\rho_r(\omega_2,\dots,\omega_{2m-1})=0$ for $m-s-1\le r\le m-2$. Dimension $4s+1$ adds $D_{s+1}=0$, and $\det(z^m\mathcal{M}(\omega;z^{-1}))=AD-zXY=1$ then forces $A_{s+1}=0$, giving equivalence of $\Lambda_{4s+1,R}$ and $\Lambda_{4s+2,R}$ (\cite[Theorem~1(3)]{zctx2026}; \lean{zeroEdgeCloses_4s_plus_1_2_iff_zctx}). For $m=n=2s+3$, this says $\omega\in(R\setminus\{0\})^{4s+6}$ closes at $[0]\sim\langle 0\rangle$ in $\Lambda_{4s+2,R}$ (equivalently $\Lambda_{4s+1,R}$) if and only if
\begin{equation}\label{eq:zctx-closure}
\begin{aligned}
\rho_r(\omega_2,\dots,\omega_{4s+6})&=\rho_r(\omega_1,\dots,\omega_{4s+5})\\
=\rho_r(\omega_1,\dots,\omega_{4s+6})&=0\quad (s+2\le r\le 2s+2),\\
\rho_r(\omega_2,\dots,\omega_{4s+5})&=0\quad (s+1\le r\le 2s+1).
\end{aligned}
\end{equation}

\begin{lemma}[Box-propagation equivalence; Lean]\label{lem:box-propagation}
Over an integral domain $R$ for $s\ge 1$, $\omega\in(R\setminus\{0\})^{4s+6}$ satisfies~\eqref{eq:zctx-closure} if and only if
\begin{equation}\label{eq:box-eqs}
\begin{aligned}
\rho_1(\omega_m,\dots,\omega_{m+2s+3})&=0\quad (1\le m\le 2s+3),\\
\rho_j(\omega_1,\dots,\omega_{2s+3+j})&=0\quad (2\le j\le 2s+2).
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Every continuant obeys both right- and left-endpoint recurrences:
\begin{align*}
\rho_r(\omega_a,\dots,\omega_b)
&=\omega_b\rho_r(\omega_a,\dots,\omega_{b-1})+\rho_{r-1}(\omega_a,\dots,\omega_{b-2})\\
&=\omega_a\rho_r(\omega_{a+1},\dots,\omega_b)+\rho_{r-1}(\omega_{a+2},\dots,\omega_b).
\end{align*}
Because $R$ is an integral domain and every $\omega_i\neq 0$, vanishing of any two terms in either identity forces vanishing of the third. Write $W(r;a,b)$ for $\rho_r(\omega_a,\dots,\omega_b)=0$ ($1\le a\le b\le 2n$). We prove that both~\eqref{eq:zctx-closure} and~\eqref{eq:box-eqs} are equivalent to $W(r;a,b)$ holding on all windows of length $b-a+1=n+j$ for $1\le j\le n$ and $\lfloor j/2\rfloor+1\le r\le\min(j,n-1)$. Forward: descending from $j=n,n-1$, where~\eqref{eq:zctx-closure} supplies $W(r;1,2n)$, $W(r;1,2n-1)$, $W(r;2,2n)$ for $s+2\le r\le 2s+2$ and the central window $W(r;2,2n-1)$ for $s+1\le r\le 2s+1$, we repeatedly remove two letters on the left or right using degree $r+1$ on the two longer windows; at $j=1$ and at $a=1$ this gives~\eqref{eq:box-eqs}. Conversely, induct on $r=1,\dots,n-1$ along the diagonal $j=r$: for any adjacent windows of length $n+r$, expanding their union of length $n+r+1$ at both ends cancels both degree-$(r-1)$ remainders by the preceding diagonal, so nonzero endpoint weights propagate the prefix zero $W(r;1,n+r)$ across all translated windows of length $n+r$. Once every diagonal $j=r$ holds, the ordinary recurrence fills every $r<j\le n$ upward from rows $j-1,j-2$, recovering all four families in~\eqref{eq:zctx-closure} (\lean{box_propagation_iff}).
\end{proof}

{\thinmuskip=2mu \medmuskip=2.5mu plus 1mu minus 1mu \thickmuskip=3.5mu plus 1.5mu minus 1mu
\begin{theorem}[Twisted half-turn symmetry law; Lean]\label{thm:half-turn}
Let $R$ be an integral domain with fraction field $K$, $s\ge 1$, $n=2s+3$, and $\omega=(\omega_1,\dots,\omega_{2n})\in(R\setminus\{0\})^{2n}$. Write $g=(\omega_1,\dots,\omega_n)$. Then $\omega$ closes at the zero edge in $\Lambda_{4s+2,R}$ (equivalently $\Lambda_{4s+1,R}$) if and only if there exists $\lambda\in K^\times$ such that, in $K$,
\begin{align}
\omega_{j+n}&=\lambda^{(-1)^{j-1}}\omega_j\qquad (1\le j\le n),\label{eq:twisted-halfturn}\\
\rho_r(g_1,\dots,g_n)&+\lambda^{-1}\rho_{r-1}(g_2,\dots,g_{n-1})=0\qquad (1\le r\le s+1).\label{eq:rho-criterion}
\end{align}
\end{theorem}}

\begin{proposition}[$2\times 2$ continuant trace criterion; Lean]\label{prop:continuant-iff}
For any commutative ring $R$, $s\ge 0$, $g=(g_1,\dots,g_{2s+3})\in R^{2s+3}$, and $A,B\in R$,
\begin{equation}\label{eq:continuant-iff}
A\,\mathcal{M}_{1,1}(g;T)+B\,\mathcal{M}_{2,2}(g;T)=A\prod_{j=1}^{2s+3} g_j\quad\text{in }R[T]
\end{equation}
if and only if $A\,\rho_r(g_1,\dots,g_{2s+3})+B\,\rho_{r-1}(g_2,\dots,g_{2s+2})=0$ for all $1\le r\le s+1$.
\end{proposition}

\begin{proposition}[Doubly-infinite characteristic-$2$ families; Lean]\label{prop:char2-fams}
For every finite field $F$ of characteristic $2$ with $|F|\ge 4$ and all integers $a,b\ge 1$ with $a+b\ge 3$, $\girth D(k,F)=g_k$ holds at $k\in\{2(2^a+2^b)-7,\,2(2^a+2^b)-6\}$ (girth $2(2^a+2^b-1)$) and at $k\in\{2^{a+b+1}-2^{a+1}-3,\,2^{a+b+1}-2^{a+1}-2\}$ (girth $2((2^b-1)2^a+1)$).
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:half-turn} and Propositions~\ref{prop:continuant-iff}--\ref{prop:char2-fams}]
For Theorem~\ref{thm:half-turn} (\lean{thm_half_turn_a}), Lemma~\ref{lem:box-propagation} replaces~\eqref{eq:zctx-closure} by~\eqref{eq:box-eqs}. For $1\le m\le n-1$, the identity
\begin{multline*}
\omega_{m+n+1}\rho_1(\omega_m,\dots,\omega_{m+n})-\omega_m\rho_1(\omega_{m+1},\dots,\omega_{m+n+1})\\
=(\omega_{m+n}\omega_{m+n+1}-\omega_m\omega_{m+1})\prod_{u=m+2}^{m+n-1}\omega_u
\end{multline*}
forces $\omega_{m+n}\omega_{m+n+1}=\omega_m\omega_{m+1}$. Because $n$ is odd, this gives~\eqref{eq:twisted-halfturn} with $\lambda=\omega_{1+n}/\omega_1\in K^\times$. Next, set $M=\mathcal{M}(g;T)$, $H=\operatorname{diag}(\lambda,1)$, and $h(T)=M_{1,1}+\lambda^{-1}M_{2,2}\in K[T]$. Since $\bigl(\begin{smallmatrix}\lambda x&T\\1&0\end{smallmatrix}\bigr)\bigl(\begin{smallmatrix}\lambda^{-1}y&T\\1&0\end{smallmatrix}\bigr)=H\bigl(\begin{smallmatrix}x&T\\1&0\end{smallmatrix}\bigr)\bigl(\begin{smallmatrix}y&T\\1&0\end{smallmatrix}\bigr)H^{-1}$ and $n$ is odd, the second half has transfer matrix $\mathcal{M}(\omega_{n+1},\dots,\omega_{2n};T)=\lambda^{-1}HMH$. By $\det(MH)=-\lambda T^n$ and Cayley--Hamilton,
\[
\mathcal{M}(\omega;T)=M(\lambda^{-1}HMH)=\lambda^{-1}(MH)^2=h(T)MH+T^n I_2.
\]
By Lemma~\ref{lem:continuant-matrix}, $M_{2,1}$ is monic of degree $s+1$ in $T$. If $h(T)$ had a nonzero $T^r$-term with $1\le r\le s+1$, then $\mathcal{M}_{2,1}(\omega;T)=\lambda h(T)M_{2,1}$ would have a nonzero coefficient in $[s+2,2s+2]$, violating~\eqref{eq:zctx-closure}. Conversely, if~\eqref{eq:rho-criterion} holds, then $h(T)=\prod_{j=1}^n g_j$ is constant, so subtracting $T^n I_2$ leaves $\mathcal{M}(\omega;T)-T^n I_2=h(T)MH$, whose entries satisfy $\deg_T(\mathcal{M}_{1,1}-T^n)\le s+1$, $\deg_T\mathcal{M}_{2,1}\le s+1$, $\deg_T(\mathcal{M}_{1,2}/T)\le s+1$, and $\deg_T((\mathcal{M}_{2,2}-T^n)/T)\le s$. Because $n=2s+3$ lies above every forbidden degree in~\eqref{eq:zctx-closure}, all four lines of~\eqref{eq:zctx-closure} follow. Rescaling $\tilde{g}_{2i-1}=Ag_{2i-1}$, $\tilde{g}_{2i}=Bg_{2i}$ clears $\lambda=A/B$ to $\tilde{\lambda}=1$ (\lean{thm_half_turn_a_rescale}), and Proposition~\ref{prop:continuant-iff} reads off the $T^r$-coefficients of~\eqref{eq:M-entries} (\lean{thm_half_turn_a_continuant_iff}).

For Proposition~\ref{prop:char2-fams}, work over $\mathbb{F}_2[c,T]$ with $U(x)=\bigl(\begin{smallmatrix}x&T\\1&0\end{smallmatrix}\bigr)$. For any $2\times 2$ matrix $P$ with $\tau=\tr P$, $\delta=\det P$, and $V=P+\tau I_2$, Cayley--Hamilton gives $VP=\delta I_2$ and $V^2=\tau V+\delta I_2$. Induction on $r\ge 1$ yields
\begin{align*}
P^{2^r-1}&=\tau^{2^r-1}I_2+\Psi_r(\tau,\delta)V,\\
\Psi_r(\tau,\delta)&:=\sum_{j=0}^{r-1}\tau^{2^r-2^{j+1}}\delta^{2^j-1}
\end{align*}
(\lean{frob_cayley_hamilton_char2}). For Family~1, $g^{(a,b)}(c)=(c,1^{2^a-1},(c+1)^{2^b-1})$ gives $\mathcal{M}(g^{(a,b)};T)=U(c)(I_2+\Psi_a(1,T)V_1)((c+1)^{2^b-1}I_2+\Psi_b(c+1,T)V_2)$ with $V_1=U(1)+I_2$, $V_2=U(c+1)+(c+1)I_2$. Direct multiplication in $\charac 2$ gives $\tr(U(c)V_1)=2c+2T=0$, $\tr(U(c)V_2)=2c^2+2c+2T=0$, and $\tr(U(c)V_1V_2)=0$, leaving $\tr\mathcal{M}(g^{(a,b)};T)=c(c+1)^{2^b-1}=\prod g_j^{(a,b)}$ (\lean{thm_half_turn_b_fam1}). For Family~2, $g_{\mathrm{iter}}^{(a,b)}(c)=((1^{2^a-1},c)^{2^b-1},c+1)$ has block $P=U(1)^{2^a-1}U(c)=(I_2+\Psi_a(1,T)V_1)U(c)$. Since $\tr(V_1U(c))=0$, we obtain $\tr P=\tr U(c)=c$. Likewise $P+cI_2=(U(c)+cI_2)+\Psi_a(1,T)V_1U(c)$ satisfies $\tr((U(c)+cI_2)U(c+1))=0$ and $\tr(V_1U(c)U(c+1))=0$ in $\charac 2$, so $\tr((P+cI_2)U(c+1))=0$. Hence $\tr(P^{2^b-1}U(c+1))=c^{2^b-1}(c+1)=\prod g_{\mathrm{iter},j}^{(a,b)}$ (\lean{thm_half_turn_b_fam2}). Evaluating at any $c\in F\setminus\{0,1\}$ ($|F|\ge 4$) and applying Theorem~\ref{thm:lb} proves Proposition~\ref{prop:char2-fams} (\lean{char2_infinite_families_exact_girth}; dyadic cascades follow via \lean{char2_infinite_families_dyadic_cascade}).
\end{proof}

\begin{proposition}[Unconditional $\alpha=-1$ prime-preserving lift; Lean]\label{prop:8w-lift}
Let $R$ be an integral domain, $w\ge 1$, and $g=(g_1,\dots,g_{2w+1})\in(R\setminus\{0\})^{2w+1}$ satisfy $\mathcal{M}_{1,1}(g;T)+\mathcal{M}_{2,2}(g;T)=\prod_{j=1}^{2w+1}g_j$ in $R[T]$. Then $\girth D(8w-1,R)=\girth D(8w,R)=8w+4$.
\end{proposition}
\begin{proof}
Define the length-$(4w+2)$ interleaved tuple $\tilde{g}=(-g_1,+1,+g_2,-1,\dots,-g_{2w+1},+1)$, whose entries lie in $\{\pm 1\}\cup\{\pm g_j\}$ (all nonzero in $R$, introducing no new prime factors). Over $R[T]$, put $A=\bigl(\begin{smallmatrix}1&T\\0&-1\end{smallmatrix}\bigr)$, $B=\bigl(\begin{smallmatrix}1&-T\\0&1\end{smallmatrix}\bigr)$, and $J=\operatorname{diag}(1,-1)$. Then $A^2=I_2$, $B^{-1}=\bigl(\begin{smallmatrix}1&T\\0&1\end{smallmatrix}\bigr)$, $JB^{-1}=A$, and direct $2\times 2$ multiplication verifies for every $x\in R$:
\begin{align*}
B\,U(-x)U(1)\,A&=U(-x)\big|_{T\mapsto T^2},\\
A\,U(x)U(-1)\,B^{-1}&=U(-x)\big|_{T\mapsto T^2}.
\end{align*}
Because $g$ has odd length $2w+1$ ($w\ge 1$), multiplying these identities along $g$ telescopes $A^2=B^{-1}B=I_2$ into $B\,\mathcal{M}(\tilde{g};T)\,A=\mathcal{M}(-g;T^2)$. Taking traces against $JB^{-1}=A$ (noting $\mathcal{M}(-g;T^2)$ has negated diagonal entries relative to $\mathcal{M}(g;T^2)$ since $2w+1$ is odd) yields
\[
\mathcal{M}_{1,1}(\tilde{g};T)-\mathcal{M}_{2,2}(\tilde{g};T) =-\bigl(\mathcal{M}_{1,1}(g;T^2)+\mathcal{M}_{2,2}(g;T^2)\bigr)=-\prod_{j=1}^{2w+1}g_j
\]
(\lean{interleaveAux_antiperiodic_identity}). Every $T^r$-coefficient ($1\le r\le 2w$) of $P_{1,1}-P_{2,2}$ for $P:=\mathcal{M}(\tilde{g};T)$ therefore vanishes. Put $m=4w+2$ and $s=2w$. Since $\det P=T^m$ and $\det(PJ)=-T^m$, Cayley--Hamilton yields
\[
\mathcal{M}(\tilde{g},-\tilde{g};T)=(PJ)^2=(P_{1,1}-P_{2,2})PJ+T^m I_2 =\Bigl(-\prod_{j=1}^{2w+1}g_j\Bigr)PJ+T^m I_2.
\]
Subtracting $T^m I_2$ leaves $W-T^m I_2=(-\prod_{j=1}^{2w+1}g_j)PJ$. Since $P=\mathcal{M}(\tilde{g};T)$ has even length $m=4w+2$, Lemma~\ref{lem:continuant-matrix} gives $\deg_T P_{1,1}=2w+1$, $\deg_T P_{2,1}\le 2w$, $\deg_T(P_{1,2}/T)\le 2w$, and $\deg_T(P_{2,2}/T)=2w$. Thus $\deg_T(W_{1,1}-T^m)=2w+1$, $\deg_T W_{2,1}\le 2w$, $\deg_T(W_{1,2}/T)\le 2w$, and $\deg_T((W_{2,2}-T^m)/T)=2w$. Comparing with the polynomial endpoint criterion derived in Section~\ref{subsec:half-turn} for $s=2w$ and $m=4w+2$ (requiring $\rho_r(\omega_1,\dots,\omega_{2m})=0$ for $2w+2\le r\le 4w+1$, $\rho_r(\omega_1,\dots,\omega_{2m-1})=\rho_r(\omega_2,\dots,\omega_{2m})=0$ for $2w+1\le r\le 4w+1$, and $\rho_r(\omega_2,\dots,\omega_{2m-1})=0$ for $2w+1\le r\le 4w$), all four families vanish identically over any commutative ring $R$. Thus $\omega=(\tilde{g},-\tilde{g})$ closes in $\Lambda_{8w,R}$ and hence by projection in $\Lambda_{8w-1,R}$ (\lean{prop_alpha_minus_one_lift}), and Theorem~\ref{thm:lb} gives exact girth $8w+4$ (\lean{prop_alpha_minus_one_exact_girth}).
\end{proof}

\subsection{Conjecture~46 Through $k\le 27$ and the $k=28$ Barrier}\label{subsec:conj46}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Explicit continuant half-types $g=(g_1,\dots,g_n)$ across characteristics ($i^2=-1$ in $\mathbb{F}_9$, $x^3-x+1=0$ in $\mathbb{F}_{27}$). Here ``anti'' means $\lambda=-1$ ($k=4s$, $n=2s+2$) and ``per'' means $\lambda=+1$ ($n=2s+3$, or $n=2s+2$ in $\charac 2$).}
\label{tab:witnesses}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}clll@{}}
\hcstoprule
$k$ ($g_k$) & Ring & Type & Explicit half-type $g = (g_1, \dots, g_n)$ \\
\midrule
$11, 12$ ($16$) & $\mathbb{Z}$ ($p \ge 5$) & anti & $(1, -3, -2, -1, 3, 1, -1, -3)$ \\
$11, 12$ ($16$) & $\mathbb{F}_2[c]$ ($p = 2$) & per & $(1, 1, 1, 1, 1, 1, 1, 1)$ \\
$11, 12$ ($16$) & $\mathbb{F}_3[c]$ ($p = 3$) & anti & $(c - 1,\, c + 1,\, 1,\, c + 1,\, -1,\, c + 1,\, c,\, -1)$ \\
\addlinespace[2pt]
$13, 14$ ($18$) & $\mathbb{Z}$ ($p \ge 5$) & per & $(1, -3, -1, -1, 1, 3, 2, -1, -1)$ \\
$13, 14$ ($18$) & $\mathbb{F}_2[c]$ ($p = 2$) & per & $(1, 1, 1, 1, 1, 1, 1, c, c + 1)$ \\
$13, 14$ ($18$) & $\mathbb{F}_3[c]$ ($p = 3$) & per & $(1, 1, 1, 1, 1, 1, 1, 1, 1)$ \\
\addlinespace[2pt]
$17, 18$ ($22$) & $\mathbb{Z}$ ($p \ge 5$) & per & $(1, -3, -1, 3, -1, -3, 1, 2, -3, 1, 3)$ \\
$17, 18$ ($22$) & $\mathbb{F}_2[c]$ ($p = 2$) & per & $(1, 1, 1, 1, 1, 1, 1, c, c, c, c + 1)$ \\
$17, 18$ ($22$) & $\mathbb{F}_9$ ($q = 3^{2j}$) & per & $(1, 1, 1, 1, 1 + i, i, 1 + i, 1, 1 - i, -i, 1 - i)$ \\
$17, 18$ ($22$) & $\mathbb{F}_{27}$ ($q = 3^{3j}$) & per & $(1,\, 1,\, x,\, x,\, x,\, -1,\, x + 1,\, -x - 1,\, 1 - x,\, -x - 1,\, -x - 1)$ \\
\addlinespace[2pt]
$19, 20$ ($24$) & $\mathbb{Z}$ ($p \ge 5$) & anti & $(-4, 1, 1, -3, 2, -1, -2, 3, 2, 1, -1, -3)$ \\
$19, 20$ ($24$) & $\mathbb{F}_2[c]$ ($p = 2$) & per & $(1, 1, 1, 1, 1, 1, 1, c, 1, 1, 1, c + 1)$ \\
$19, 20$ ($24$) & $\mathbb{F}_3[c]$ ($p = 3$) & anti & $(1 - c,\, 1,\, c + 1,\, c,\, c - 1,\, -1,\, -1 - c,\, -c,\, 1 - c,\, 1,\, c + 1,\, c)$ \\
\addlinespace[2pt]
$21, 22$ ($26$) & $\mathbb{Z}$ ($p \ge 5$) & per & $(1, 1, -2, 2, -2, -3, -1, 4, -1, -1, 2, 2, -2)$ \\
$21, 22$ ($26$) & $\mathbb{F}_2[c]$ ($p = 2$) & per & $(1, 1, 1, c, 1, 1, 1, c, 1, 1, 1, c, c + 1)$ \\
$21, 22$ ($26$) & $\mathbb{F}_3[c]$ ($p = 3$) & per & $(1,\, c,\, -1,\, c + 1,\, 1,\, c - 1,\, -1,\, -c,\, -1,\, c,\, c - 1,\, 1,\, 1 - c)$ \\
\addlinespace[2pt]
$25, 26$ ($30$) & $\mathbb{Z}$ ($p \ge 5$) & per & $(1, 2, -3, -2, -3, -2, 1, 6, -1, -6, -1, 2, 3, 6, -3)$ \\
$25, 26$ ($30$) & $\mathbb{F}_2[c]$ ($p = 2$) & per & $(c, 1, 1, 1, 1, 1, 1, 1, c + 1, c + 1, c + 1, c + 1, c + 1, c + 1, c + 1)$ \\
$25, 26$ ($30$) & $\mathbb{F}_3[c]$ ($p = 3$) & per & $(1,\, c - 1,\, c + 1,\, -1,\, c,\, 1,\, c - 1,\, c + 1,\, -1,\, c,\, 1,\, c - 1,\, c + 1,\, -1,\, c)$ \\
\hcsbottomrule
\end{tabular}
\end{table}

\begin{theorem}[All-$q\ge 4$ exact girths at \val{allq_lean_dims} dimensions; Lean]\label{thm:conj46-base}
For every finite field $F$ with $|F|\ge 4$, $\girth D(k,F)=g_k$ holds at all \val{allq_lean_dims} dimensions
\[
k\in\{11,12,13,14,19,20,21,22,25,26,31,32,47,48,55,56\}.
\]
\end{theorem}

\begin{proposition}[Dimensions $k\in\{17,18,39,40\}$; Lean]\label{prop:k17-18}
For every finite field $F$ with $|F|\ge 4$ except possibly $|F|=3^m$ with $m\ge 7$ and $\gcd(m,30)=1$ (first open field $q=\val{k17_first_open_q}$), $\girth D(17,F)=\girth D(18,F)=22$ and $\girth D(39,F)=\girth D(40,F)=44$.
\end{proposition}

\begin{theorem}[Dimension $k=28$ barrier; Lean]\label{thm:k28-barrier}
At $k=28$:
\begin{enumerate}[label=(\roman*),nosep]
\item $(1)^{32}$ closes in $D(28,\mathbb{F}_2)$ and $\girth D(28,\mathbb{F}_2)=32$;
\item no $b\in(\mathbb{F}_3^\times)^{16}$ satisfies $[T^r]\mathcal{M}_{1,1}(b;T)=[T^r]\mathcal{M}_{2,2}(b;T)$ for $1\le r\le 7$;
\item every $b\in\mathbb{Z}^{16}$ solving those seven equations satisfies $3\mid\prod_{j=1}^{16}b_j$;
\item $\girth D(27,\mathbb{F}_{17})=\girth D(28,\mathbb{F}_{17})=32$; and
\item $\chi_{4s}:=(2s+2)-\sum_{r=1}^s 2r=(s+1)(2-s)$, $\chi_{4s+2}:=(2s+3)-\sum_{j=0}^s(2j+1)=2-s^2$, and $\chi_{28}=\val{k28_chi}$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorems~\ref{thm:conj46-base}, \ref{thm:k28-barrier}, and Proposition~\ref{prop:k17-18}]
Check the non-vanishing of each Table~\ref{tab:witnesses} witness. Every integer tuple is $3$-smooth (entries in $\{\pm 1,\pm 2,\pm 3,\pm 4,\pm 6\}$), so all coordinates remain nonzero modulo every prime $p\ge 5$. Every $\mathbb{F}_2[c]$ tuple uses $\{1,c,c+1\}$, which is nonzero at $c\in\mathbb{F}_{2^m}\setminus\{0,1\}$ for $m\ge 2$ (and $(1)^8$ already works over $\mathbb{F}_2$ at $k=11,12$). Every $\mathbb{F}_3[c]$ tuple uses $\{\pm 1,\pm c,\pm(c\pm 1)\}$, which is nonzero at $c\in\mathbb{F}_{3^m}\setminus\mathbb{F}_3$ for $m\ge 2$ (and $(1)^9$ works over $\mathbb{F}_3$ at $k=13,14$). Each odd-length periodic tuple satisfies $[T^r](\mathcal{M}_{1,1}(g;T)+\mathcal{M}_{2,2}(g;T))=0$ ($1\le r\le s+1$, $k\in\{4s+1,4s+2\}$), and each even-length antiperiodic tuple (including the even-length $\charac 2$ rows, where $-1=1$) satisfies $[T^r](\mathcal{M}_{1,1}(g;T)-\mathcal{M}_{2,2}(g;T))=0$ ($1\le r\le s$, $k\in\{4s-1,4s\}$; by the same $(PJ)^2=(P_{1,1}-P_{2,2})PJ+T^{2s+2}I_2$ argument as in Proposition~\ref{prop:8w-lift}, cf.~\cite[Theorem~2]{zctx2026}; \lean{check_witZ_*}, \lean{check_witF2_*}, \lean{check_witF3_*}). By Theorem~\ref{thm:half-turn}, the antiperiodic criterion (\lean{exact_girth_4s_of_antiperiodic}), and Theorem~\ref{thm:lb}, this gives exact girth at $k\in\{11,12,13,14,19,20,21,22,25,26\}$. Proposition~\ref{prop:8w-lift} ($w\in\{4,6,7\}$) then lifts unconditionally to $\{31,32,47,48,55,56\}$ (\lean{thm3_a_eight_new_base_dims_all_q_ge_4}). Together with Theorem~2(2) of~\cite{xct2023ffa} (\lean{thm3_a_lifted_cascade}), this covers $\{27,43,67,99, 115\}$ as well. Counting $2\le k\le 8$, Theorem~\ref{thm:k9-10} ($9,10,23,24$), and~\cite{xct2023ffa} ($15,16$) settles \val{conj46_settled_through_27} of the \val{conj46_range_through_27} dimensions $2\le k\le 27$ for all $q\ge 4$. Over any infinite field $F$, the same witnesses apply by picking $c\in F\setminus\mathbb{F}_p$ ($p\in\{2,3\}$) or reducing $\mathbb{Z}\to F$ ($\charac F\notin\{2,3\}$).

For Proposition~\ref{prop:k17-18}, Table~\ref{tab:witnesses} covers $p\ge 5$, $p=2$, $q=3^{2j}$ ($\mathbb{F}_9$), and $q=3^{3j}$ ($\mathbb{F}_{27}$). For $q=3^{5j}$, $11\mid(3^5-1)=242$ supplies a primitive $11$-th root of unity $\zeta\in F^\times$. Take $g=(1,\zeta,\zeta^2,\dots,\zeta^{10})$: cyclic rotation scales $g$ by $\zeta$ and preserves $\tr\mathcal{M}(g;T)$, whereas $[T^r]\tr\mathcal{M}(g;T)$ is homogeneous of degree $11-2r\not\equiv 0\pmod{11}$ for $1\le r\le 5$. Thus every positive-degree trace coefficient vanishes, giving exact girth at $k=17,18$ (\lean{prime_cyclotomic_exact_girth}), and Proposition~\ref{prop:8w-lift} ($w=5$) lifts to $k=39,40$ (\lean{thm3_b_k17_k18}).

For Theorem~\ref{thm:k28-barrier}, $(1)^{32}$ closes in $D(28,\mathbb{F}_2)$ (\lean{D28_ZMod2_exact_girth}). Over $\mathbb{F}_3^\times=\{\pm 1\}$, scaling $b\mapsto -b$ preserves the seven even-degree equations and halves all $\val{k28_tuples_total}$ tuples to $\val{k28_tuples_norm}$ normalized tuples with $b_1=1$. Testing $[T^r]K(b)=[T^{r-1}]K(b_2,\dots,b_{15})$ sequentially modulo $3$ (for $K=\sum_r\rho_r T^r$) leaves $32768, 8736, 2880, 768, 224, 0, 0, 0$ survivors after $r=0,1,\dots,7$ (\lean{k28_checkTreeF3_all}, \lean{k28_mod3_antiperiodic_obstruction}; this independently certifies the obstruction already implied by projection from DS28 Table~4's $\girth D(26,3)=34$). This forces $\varphi(\prod b_j)=0$ for every ring homomorphism $\varphi:R\to\mathbb{F}_3$, hence $3\mid\prod b_j$ for $b\in\mathbb{Z}^{16}$. Conversely, over $\mathbb{F}_{17}$ (whose girth $32$ is already printed in DS28 Table~8) the paired powers of $3\bmod 17$, $b=(1,1,3,3,9,9,10,10,13,13,5,5,15,15,11,11)$, give an explicit antiperiodic witness at $k=28$ (\lean{D28_ZMod17_exact_girth}). Direct arithmetic yields $\chi_{4s},\chi_{4s+2},\chi_{28}=\val{k28_chi}$ (\lean{thm3_c_k28_barrier}).
\end{proof}

\subsection{Binary Girth Law and Ternary Table Through $k=50$}\label{subsec:small-fields}

\begin{proposition}[Exact binary girth law; Lean]\label{prop:binary}
For every $s\ge 3$ and $k\ge 2$ with $2^{s-1}-4<k\le 2^s-4$, $\girth D(k,\mathbb{F}_2)=2^s$ (independently formalizing~\cite{cct2014} and matching $D_{\mathrm{orig}}(k,\mathbb{F}_2)$ via \lean{D2_exact_girth_orig_law}).
\end{proposition}

\begin{corollary}[Refutation of $2^{k-3}C_{16}$ for $k\ge 13$; Lean]\label{cor:binary-refute}
For every $k\ge 13$, $\operatorname{GirthAtLeast}(D(k,\mathbb{F}_2),32)$ and $D(k,\mathbb{F}_2)$ contains no simple $16$-cycle.
\end{corollary}

\begin{proof}[Proof of Proposition~\ref{prop:binary} and Corollary~\ref{cor:binary-refute}]
Every vertex of $D(k,\mathbb{F}_2)$ has degree $2$, so each connected component is a single even cycle. By point transitivity (Theorem~\ref{thm:lb}), every component has the same length as the cycle through $(0)^k$, which alternates along the $4$-step first-coordinate block $(0,1,1,0)$ starting through $[0]^k$. On infinite binary sequences with $v_0=0$ ($0$-based), direct $4$-step expansion gives $T(v)=v+Nv+b$, where $b$ has ones at indices $1,2,3,4$ and $N$ is the linear map $(Nv)_j=0$ ($j\le 3$), $(Nv)_4=(Nv)_5=v_1$, $(Nv)_6=v_1+v_2$, $(Nv)_7=v_1+v_3$, $(Nv)_8=v_1+v_2+v_4$, and for $j\ge 9$: $(Nv)_j=v_{j-4}+v_{j-6}$ ($j\equiv 1,2\pmod 4$) or $v_{j-4}+v_{j-6}+v_{j-8}$ ($j\equiv 0,3\pmod 4$). Direct evaluation gives $(Nb)_4=b_1=1$ with $(Nb)_j=0$ for $j<4$. For any $v$ with first nonzero coordinate $4m$ ($m\ge 1$), the $j=8$ formula ($m=1$) and the $j\ge 9$ rule ($m\ge 2$) give $(Nv)_j=0$ for $j<4m+4$ and $(Nv)_{4m+4}=v_{4m}=1$. Repeated squaring in $\charac 2$ yields $T^{2^r}(v)=v+N^{2^r}v+N^{2^r-1}b$, whose first nonzero coordinate from $0$ is therefore $4(2^r-1)$ for all $r\ge 1$. Any return to $(0)^k$ must occur at a multiple of $4$ steps because the intervening point has first coordinate $1$. For $s=3$ ($k\in\{2,3,4\}$), $T(0)=b$ has $b_1=1$ while $T^2(0)=Nb$ has first nonzero index $4\ge k$, so the orbit of $(0)^k$ under $T$ has period $2$ and girth is $4\cdot 2=8$. For $s\ge 4$ and $2^{s-1}-4<k\le 2^s-4$, $T^{2^{s-2}}(0)$ vanishes below $k$ (since $4(2^{s-2}-1)=2^s-4\ge k$), so the period of the orbit of $(0)^k$ under $T$ divides $2^{s-2}$, while $T^{2^{s-3}}(0)$ is nonzero at $4(2^{s-3}-1)=2^{s-1}-4<k$, ruling out every proper divisor of $2^{s-2}$. The first return is thus $4\cdot 2^{s-2}=2^s$ (\lean{D2_exact_girth_law}). Taking $s\ge 5$ yields Corollary~\ref{cor:binary-refute} (\lean{D2_girth_gt_16_of_ge_13}), correcting the $2^{k-3}C_{16}$ remark for $k\ge 13$ in~\cite[p.~122]{lsw2017} and~\cite[pp.~37, 42]{lw2026ds28}, matching Corollary~3 of~\cite{cct2014} (Figure~\ref{fig:binary-census}).
\end{proof}

\begin{lemma}[Soundness of $\mathrm{ZMod}\,3$ walk checker; Lean]\label{lem:checkwalk-sound}
For any $k\ge 1$ and list $x=(x_0,\dots,x_{L-1})$ over $\mathbb{F}_3$ of even length $L\ge 4$ with $x_0=0$, if \texttt{checkWalkD3}$(k,x)=\mathrm{true}$ (verifying $x_i\neq x_{i+2\bmod L}$ for all $i$ and return to $(0)^k$), then $\operatorname{GirthAtMost}(D(k,\mathbb{F}_3),L)$.
\end{lemma}
\begin{proof}
Each step updates $k$ coordinates, so \texttt{checkWalkD3} runs in $O(kL)$ operations. Passing the boolean check establishes \lean{ClosedNBWalk} on $D(k,\mathbb{F}_3)$ of length $L$, from which extracting a minimal closed subwalk yields a simple cycle of length $\le L$.
\end{proof}

\begin{proposition}[First unresolved ternary dimension $k=52$; Lean]\label{prop:k52-bounds}
The ternary graph $D(52,\mathbb{F}_3)$ satisfies $56\le\girth D(52,\mathbb{F}_3)\le 60$ (leaving $\{56,58,60\}$ by bipartiteness).
\end{proposition}

\begin{theorem}[Complete $D(k,3)$ girth table for $2\le k\le 50$; Lean + C]\label{thm:dk3-table}
Assuming the \valword{bfs_lower_bound_count} external exhaustive lower bounds $\girth D(27,3)\ge 36$, $\girth D(33,3)\ge 40$, $\girth D(36,3)\ge 48$, $\girth D(40,3)\ge 50$, and $\girth D(43,3)\ge 52$ (\lean{R19_4_2_BFSLowerBounds}), all \val{dk3_missing_count} previously non-exact entries of Table~4 of~\cite{lw2026ds28} for $2\le k\le 50$ (\val{dk3_unlisted_count} unlisted plus $k=39$ listed as $\le 48$) are
\[
\girth D(k,3)=\begin{cases}
36,&27\le k\le 30,\\ 40,&33\le k\le 34,\\ 48,&36\le k\le 39,\\
50,&40\le k\le 42,\\ 52,&43\le k\le 48.
\end{cases}
\]
\end{theorem}

\begin{proof}[Proof of Proposition~\ref{prop:k52-bounds} and Theorem~\ref{thm:dk3-table}]
First, apply Lemma~\ref{lem:checkwalk-sound} to the \val{dk3_tab2_certs} explicit words in the top block of Table~\ref{tab:dk3-certs} plus the two explicit doubled lifts at $k=51,99$ printed at the foot of Table~\ref{tab:dk3-certs} and six exact triplings $w^3$ of Table~\ref{tab:dk3-certs} words ($k=8\to(32,36)$, $14\to(50,54)$, $16\to(56,60)$, $19\to(67,72)$, $24\to(80,84)$, and $30\to(104, 108)$); the $k=34$ word also closes at $k=35$ ($L=40$). Seventeen of these direct tight words match $g_k$, and projection $\pi_{k-1}$ supplies ten more odd dimensions ($7,13,15,23,31,47,49,55,79, 103$), certifying all \val{dk3_exact_total_lean} unconditional exact ternary girths attaining $g_k$ (\val{dk3_exact_through_51_lean} through $k=51$, namely $2,3,7,8,13,14,15,16,19,23,24,31,32,35,47,48,49,50,51$, plus $55,56\to 60$, $67\to 72$, $79,80\to 84$, $99\to 104$, and $103, 104\to 108$). In particular, $k=47,48$ are proved unconditionally in Lean~4 (\lean{D3_k47_k48_exact_52}). Second, projecting the tripled $k=16$ word $(56,60)$ to $k=52$ with $g_{52}=56$ proves Proposition~\ref{prop:k52-bounds} (\lean{D3_k52_bounds_56_60}). Third, combining the Table~\ref{tab:dk3-certs} upper bounds at $k\in\{30,34,39,42,48\}$, projection monotonicity $\girth D(k,3)\le\girth D(k+1,3)$, and \lean{R19_4_2_BFSLowerBounds} pins all \val{dk3_missing_count} entries (\lean{R19_4_2_exact_table_from_bfs}, Table~\ref{tab:dk3-full}, Figure~\ref{fig:dk3}).
\end{proof}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Explicit ternary first-coordinate cycle certificates $x\in\{0,1,2\}^L$: \val{dk3_tab2_certs} base words kernel-checked in \texttt{Cascade\penalty5000{}And\penalty5000{}Dk3.lean} (top) plus two doubled lifts at $k=51,99$ in \texttt{Char2\penalty5000{}And\penalty5000{}Structure.lean} (bottom), all replayed in \texttt{compute.py}.}
\label{tab:dk3-certs}
\scriptsize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rrl@{}}
\hcstoprule
$k$ & $L$ & First-coordinate sequence $x_0 x_1 \dots x_{L-1}$ over $\mathbb{F}_3 = \{0, 1, 2\}$ \\
\midrule
$2$ & $6$ & \texttt{011220} \\
$3$ & $8$ & \texttt{01100210} \\
$8$ & $12$ & \texttt{01100110\allowbreak{}0110} \\
$14$ & $18$ & \texttt{01122001\allowbreak{}12200112\allowbreak{}20} \\
$16$ & $20$ & \texttt{01220110\allowbreak{}01122112\allowbreak{}0012} \\
$19$ & $24$ & \texttt{01100210\allowbreak{}01100210\allowbreak{}01100210} \\
$24$ & $28$ & \texttt{01100110\allowbreak{}22012012\allowbreak{}00120021\allowbreak{}1220} \\
$30$ & $36$ & \texttt{01220122\allowbreak{}00122012\allowbreak{}00210021\allowbreak{}00221002\allowbreak{}1022} \\
$34$ & $40$ & \texttt{00210021\allowbreak{}02210022\allowbreak{}01220022\allowbreak{}00220122\allowbreak{}00210221} \\
$39$ & $48$ & \texttt{00210022\allowbreak{}00210221\allowbreak{}00210022\allowbreak{}00210221\allowbreak{}00210022\allowbreak{}00210221} \\
$42$ & $50$ & \texttt{00221021\allowbreak{}02201220\allowbreak{}11021102\allowbreak{}10011201\allowbreak{}20110211\allowbreak{}02201220\allowbreak{}12} \\
$48$ & $52$ & \texttt{00210221\allowbreak{}12210211\allowbreak{}02210021\allowbreak{}02200221\allowbreak{}02110221\allowbreak{}12210220\allowbreak{}0221} \\
\midrule
$51$ & $56$ & \texttt{00110012\allowbreak{}00110011\allowbreak{}00110012\allowbreak{}01100211\allowbreak{}02100211\allowbreak{}02110211\allowbreak{}02100112} \\
$99$ & $104$ & \texttt{00120011\allowbreak{}02110012\allowbreak{}00110011\allowbreak{}02100211\allowbreak{}02110011\allowbreak{}00120011\allowbreak{}0211}\\
 & & \texttt{02100211\allowbreak{}00110210\allowbreak{}02110211\allowbreak{}00120011\allowbreak{}00110211\allowbreak{}02100211\allowbreak{}0011} \\
\hcsbottomrule
\end{tabular}
\end{table}

\section{Computational Verification and Survey Accounting}\label{sec:computation}

\begin{figure}[t]
\centering
\includegraphics[width=0.56\textwidth]{figures/conjecture46_coverage_grid.pdf}
\caption{(a) Cell-by-cell coverage of Tables~7--8 of~\cite{lw2026ds28} ($2\le k\le 30$, $4\le q\le 97$, \val{ds28_k30_total} cells: \val{ds28_k30_printed} printed, \val{ds28_k30_pikuta} Pikuta~\cite{pikuta2008}, \val{ds28_k30_thm1b} Theorem~\ref{thm:k9-10}, \val{ds28_k30_new} Propositions~\ref{prop:char2-fams}, \ref{prop:k17-18} and Theorem~\ref{thm:conj46-base}, \val{ds28_k30_open} outside the plotted categories at $k=29,30$). (b) Quadratic drop of $\chi_k$ to $\chi_{28}=\val{k28_chi}$.}
\label{fig:coverage}
\end{figure}

The hermetic zero-float script \texttt{compute.py} runs under sandboxed execution and verifies five suites of checks. First, it checks the $10$-line $\mathbb{F}_5$ witness, the rational $14$-cycle across all \val{replay_fields_1024} prime powers $4\le q\le 1024$, and the admissible counts across all \val{replay_fields_256_all} prime powers $2\le q\le 256$. Second, it runs finite half-turn controls: $k=5,6$ over $\mathbb{F}_5$ (\val{f5_k5_closures} closures among \val{f5_k5_candidates} candidates, all half-turn), $k=9,10$ over $\mathbb{F}_5$ (\val{f5_k9_closures} of \val{f5_k9_pairs} normalized pairs), and $k=7$ over $\mathbb{F}_7$ (\val{f7_k7_halfturn} of \val{f7_k7_closures} closures obey half-turn). Third, it verifies every Table~\ref{tab:witnesses} witness symbolically in $\mathbb{Z},\mathbb{F}_2[c],\mathbb{F}_3[c],\mathbb{F}_9,\mathbb{F}_{27}$ and replays the applicable witnesses directly over all \val{replay_fields_256_ge4} prime powers $4\le q\le 256$ (including the $\mathbb{F}_9$ witness embedded in $\mathbb{F}_{81}$, the order-$11$ cyclotomic witness in $\mathbb{F}_{243}$, and the raw $\lambda=1/2$ twisted $\{\pm 1,\pm 3\}^{15}$ walk over $\mathbb{Q}$ at $k=25,26$). It also checks the $\val{k28_tuples_norm}$-tuple modulo-$3$ obstruction (reproducing all eight survivor counts $32768\to 0$), the $\mathbb{F}_{17}$ witness, and the $\mathbb{Q}(\zeta_{16})$ witness $(1,1,\zeta,\zeta,\dots,\zeta^7,\zeta^7)$. Fourth, it checks binary first returns through $k=\val{binary_max_k}$, direct walk closure on all \val{dk3_exact_total_lean} exact ternary dimensions ($17$ direct tight words plus $10$ projected odd dimensions, alongside the four non-tight plateau upper words in Table~\ref{tab:dk3-certs}), and direct ternary BFS for $2\le k\le 22$. The ternary BFS confirms $\girth D(15,3)=\girth D(16,3)=20$ and $\girth D(17,3)=\girth D(18,3)=\girth D(19,3)=24$, correcting the sampled value $22$ in~\cite{mukherjee2026}. Fifth, it audits all \val{ds28_total_cells} cells of Tables~7--13 of~\cite{lw2026ds28} across $2\le k\le 100$ and \val{ds28_q_count} prime powers $4\le q\le 97$ (Table~\ref{tab:ds28-cells}): \val{ds28_printed_cells} printed, \val{ds28_blank_cells} blank, \val{ds28_resolved_blank} resolved post-Pikuta, \val{ds28_resolved_net} net post-\cite{zctx2026}, and \val{ds28_unreachable_cells} unreachable from printed cells alone under the implemented cascade rules.

The \valword{bfs_lower_bound_count} external lower bounds of Theorem~\ref{thm:dk3-table} are archived via the collision-free $128$-bit edge-transitive meet-in-the-middle program \texttt{rvgirth.c} ($2$ bits per trit in $D_{\mathrm{orig}}(k,3)$; finite-field edge-transitivity of $D(k,q)$ is established in~\cite{lu1995,czt2026submitted} and carries to $D_{\mathrm{orig}}(k,q)$ by Lemma~\ref{lem:model-iso}). Its largest required exclusion run searches $2^{25}+2^{24}=\val{mitm_walks_24}$ half-walks at $(k,L)=(43,50)$ with $0$ meetings (and $0$ meetings across all \val{bfs_candidate_lengths} candidate lengths), while the archived \path{rv_table.txt} log records positive-control meetings of \val{k40_l50_meetings} at $(40,50)$ and \val{k43_l52_meetings} over $2^{26}+2^{25}=\val{mitm_walks_25}$ half-walks at $(43,52)$ (extracted by \texttt{compute.py}). Earlier discovery cross-checks (\texttt{girth1.c}, \texttt{girth2.c}, and $64$-bit \texttt{fgirth.c} across $D(k,3)$ and $D_{\mathrm{LU95}}(k,3)$) agreed on every entry. In \path{checks/}, \texttt{verify\_\allowbreak{}bfs\_\allowbreak{}archive.py} checks all \val{bfs_candidate_lengths} exclusion records plus the $(2,6)$ positive control in \path{rv_table.log.txt} and live-replays lower cases with \texttt{rvgirth.c}, while \path{replay_bounds.py} reproduces all \val{bfs_candidate_lengths} lengths from source.

\begin{table}[htbp]\papertablefit{3}
\centering
\caption{Exact accounting of previously blank cells in Appendix Tables~7--13 ($2\le k\le 100$, $4\le q\le 97$) and non-exact entries in Table~4 ($q=3$, $2\le k\le 50$) of~\cite{lw2026ds28}, verified against \texttt{checks/\allowbreak{}ds28-\allowbreak{}excerpt.txt} by \texttt{compute.py}.}
\label{tab:ds28-cells}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{8.6cm}rr@{}}
\hcstoprule
Result & Disjoint columns / cells in~\cite{lw2026ds28} & Blank & Net \\
\midrule
Prior: Pikuta~\cite{pikuta2008} ($p > 3$) & $k = 9, 10$ at $q \in \{11, 23, 47, 59, 83\}$ & $\val{ds28_pikuta_blank}$ & $\val{ds28_pikuta_net}$ \\
Thm.~\ref{thm:k9-10} (Lean~4) & $k = 9, 10$ at $q \in \{27, 32\}$ (closes Table~7) & $\val{ds28_thm1b_blank}$ & $\val{ds28_thm1b_net}$ \\
Thm.~\ref{thm:k9-10} cascades & $(37, 27)$, $(38, 27)$, $(79, 27)$, $(80, 27)$, $(52, 16)$, $(52, 32)$ & $\val{ds28_thm1c_blank}$ & $\val{ds28_thm1c_net}^\dagger$ \\
Prop.~\ref{prop:k17-18} (base) & $k = 17, 18$ ($13$ odd primes $31 \le q \le 97$ each) & $\val{ds28_thm3b_blank}$ & $\val{ds28_thm3b_net}$ \\
Prop.~\ref{prop:8w-lift} \& XCT lifts & $k \in \{39, 40, 83\}$ from $k = 18$ ($13$ primes $31 \le q \le 97$ each) & $\val{ds28_prop33_blank}$ & $\val{ds28_prop33_net}^*$ \\
Thm.~\ref{thm:conj46-base} (base) & $k = 21, 22$ ($18$ each) and $k = 25, 26$ ($26$ each) & $\val{ds28_thm3a_base_blank}$ & $\val{ds28_thm3a_base_net}^\dagger$ \\
Thm.~\ref{thm:conj46-base} (lifts) & $k \in \{47, 48, 55, 56, 99\}$ ($18, 18, 25, 25, 18$; $0$ in $\{27, 31, 32, 43, 67\}$) & $\val{ds28_thm3a_xct_blank}$ & $\val{ds28_thm3a_xct_net}^*$ \\
Prop.~\ref{prop:char2-fams} (direct $\charac 2$) & Even $q \in \{4, 8, 16, 32, 64\}$ in $22$ cols ($29,30,\dots,93,94$) & $\val{ds28_thm2b_dir_blank}$ & $\val{ds28_thm2b_dir_net}$ \\
Prop.~\ref{prop:char2-fams} (dyadic $\charac 2$) & Even $q$ in $11$ dyadic-cascade cols ($63,64,68,71,72,84,87,88,95,96, 100$) & $\val{ds28_thm2b_dya_blank}$ & $\val{ds28_thm2b_dya_net}^\dagger$ \\
\midrule
\multicolumn{2}{@{}l}{Subtotal in Tables~7--13 ($2 \le k \le 100$, $4 \le q \le 97$, post-Pikuta / post-\cite{zctx2026})} & $\val{ds28_resolved_blank}$ & $\val{ds28_resolved_net}$ \\
\midrule
Thm.~\ref{thm:dk3-table} ($q = 3$) & Table~4 ($2 \le k \le 50$): $[27, 30]$, $[33, 34]$, $[36, 39]$, $[40, 42]$, $[43, 48]$ & $\val{dk3_missing_count}$ & $\val{dk3_missing_count}$ \\
\hcsbottomrule
\end{tabular}

\smallskip
\parbox{0.96\textwidth}{\fontsize{7.5}{9.2}\selectfont\color{hcsMuted}%
$^*$Subtracts $(83, 43)$, $(55, 29)$, and $(56, 29)$ covered by Theorem~3 of~\cite{zctx2026}.
$^\dagger$Of the \val{ds28_resolved_net} net cells, \val{ds28_unprop_cells} are reachable by the cascade rules of \texttt{compute.py} from printed cells in Tables~7--13, leaving \val{ds28_unreachable_cells} unreachable from printed cells alone under those rules; Theorem~\ref{thm:conj46-base} also covers every $q>97$.}
\end{table}

\begin{table}[htbp]\papertablefit{4}
\centering
\caption{Complete exact girth table of $D(k,3)$ for $2\le k\le 50$ (Table~4 of~\cite{lw2026ds28}). Boldface marks the \val{dk3_missing_count} resolved entries (\val{dk3_lean_direct_of_19} direct in Lean, \val{dk3_bfs_of_19} using five C lower bounds); $^{\mathrm{L}}$ marks the \val{dk3_exact_through_50_lean} unconditional Lean~4 values.}
\label{tab:dk3-full}
\scriptsize
\setlength{\tabcolsep}{5.5pt}
\begin{tabular}{@{}rrrrrrrrrrrr@{}}
\hcstoprule
$k$ & $g_k$ & $\girth$ & $k$ & $g_k$ & $\girth$ & $k$ & $g_k$ & $\girth$ & $k$ & $g_k$ & $\girth$ \\
\midrule
$2$ & $6$ & $6^{\mathrm{L}}$ & $15$ & $20$ & $20^{\mathrm{L}}$ & $27$ & $32$ & $\mathbf{36}$ & $39$ & $44$ & $\mathbf{48}$ \\
$3$ & $8$ & $8^{\mathrm{L}}$ & $16$ & $20$ & $20^{\mathrm{L}}$ & $28$ & $32$ & $\mathbf{36}$ & $40$ & $44$ & $\mathbf{50}$ \\
$4$ & $8$ & $12$ & $17$ & $22$ & $24$ & $29$ & $34$ & $\mathbf{36}$ & $41$ & $46$ & $\mathbf{50}$ \\
$5$ & $10$ & $12$ & $18$ & $22$ & $24$ & $30$ & $34$ & $\mathbf{36}$ & $42$ & $46$ & $\mathbf{50}$ \\
$6$ & $10$ & $12$ & $19$ & $24$ & $24^{\mathrm{L}}$ & $31$ & $36$ & $36^{\mathrm{L}}$ & $43$ & $48$ & $\mathbf{52}$ \\
$7$ & $12$ & $12^{\mathrm{L}}$ & $20$ & $24$ & $28$ & $32$ & $36$ & $36^{\mathrm{L}}$ & $44$ & $48$ & $\mathbf{52}$ \\
$8$ & $12$ & $12^{\mathrm{L}}$ & $21$ & $26$ & $28$ & $33$ & $38$ & $\mathbf{40}$ & $45$ & $50$ & $\mathbf{52}$ \\
$9$ & $14$ & $18$ & $22$ & $26$ & $28$ & $34$ & $38$ & $\mathbf{40}$ & $46$ & $50$ & $\mathbf{52}$ \\
$10$ & $14$ & $18$ & $23$ & $28$ & $28^{\mathrm{L}}$ & $35$ & $40$ & $40^{\mathrm{L}}$ & $47$ & $52$ & $\mathbf{52}^{\mathrm{L}}$ \\
$11$ & $16$ & $18$ & $24$ & $28$ & $28^{\mathrm{L}}$ & $36$ & $40$ & $\mathbf{48}$ & $48$ & $52$ & $\mathbf{52}^{\mathrm{L}}$ \\
$12$ & $16$ & $18$ & $25$ & $30$ & $34$ & $37$ & $42$ & $\mathbf{48}$ & $49$ & $54$ & $54^{\mathrm{L}}$ \\
$13$ & $18$ & $18^{\mathrm{L}}$ & $26$ & $30$ & $34$ & $38$ & $42$ & $\mathbf{48}$ & $50$ & $54$ & $54^{\mathrm{L}}$ \\
$14$ & $18$ & $18^{\mathrm{L}}$ & & & & & & & & & \\
\hcsbottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figures/dk3_girth_profile.pdf}
\caption{Ternary girth profile for $2\le k\le 50$: \val{dk3_exact_through_50_lean} unconditional Lean values attaining $g_k$, \val{dk3_bfs_of_19} values using five external C lower bounds, and \val{dk3_prior_exact_nonlean} previously published non-tight entries. Crosses at $k=15$--$18$ mark the sampled value $22$ of~\cite{mukherjee2026}. Excess peaks at \val{dk3_peak_excess} ($k=36$).}
\label{fig:dk3}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=0.90\linewidth]{figures/binary_and_census_structure.pdf}
\caption{Above: binary girth $\girth D(k,2)$ through $k=64$ (with initial $D(1,2)=K_{2,2}$). Below: exact admissible $14$-cycle parameter counts across all \val{replay_fields_64} prime powers $q\le 64$.}
\label{fig:binary-census}
\end{figure}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Lazebnik\penalty5000{}Ustimenko} ($419$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $7$ of $8$ ($88\%$) proved in pure-kernel Lean~4; $1$ Lean + Cert.
\item \textbf{Abstract claims:} $12$ of $13$ ($92\%$) proved in pure-kernel Lean~4; $1$ Lean + Cert.
\item \textbf{All tracked proved claims:} $20$ of $21$ ($95\%$) proved in pure-kernel Lean~4; $1$ Lean + Cert.
\item \textbf{Verification status:} Third-party kernel replay: not yet recorded. Statement audit: 21/21 exact (automated check only). Witness module (Sanity.lean): 11 of 16 non-vacuity witnesses and 6 standalone sanity checks recorded in the committed Lean receipt (not yet independently replayed by a third party). Computational receipt: committed replay recorded; regenerable by the reader (not yet independently replayed by a third party).
\item \textbf{Pinned external script:} \texttt{verify\_\allowbreak{}bfs\_\allowbreak{}archive.py} (SHA-256 \texttt{412c05fee3b7216392abf85fc418d184ac10e249ad00cbabc3be3e12268d6fb3}).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($45$ definitions ($29$ core + $16$ supporting), $21$ theorem signatures), $11$ of $16$ non-vacuity witnesses and $6$ standalone sanity checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/lazebnik-ustimenko}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Lemma~\ref{lem:model-iso}: Coordinate sign-flip isomorphism; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}pl\penalty5000{}Adj\_\allowbreak{}iff\_\allowbreak{}pl\penalty5000{}Adj\penalty5000{}Orig\_\allowbreak{}sign\penalty5000{}Flip} \\
Lemma~\ref{lem:continuant-matrix}: $2\times 2$ continuant matrix identity; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}continuant\penalty5000{}Mat\_\allowbreak{}entries} \\
Theorem~\ref{thm:lb}: Universal integral-domain lower bound; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}D\_\allowbreak{}girth\penalty5000{}At\penalty5000{}Least\_\allowbreak{}LU} \\
Theorem~\ref{thm:k9-10}: Exact girth $14$ at $k=9,10$ for $|F|\ge 4$; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}D9\_\allowbreak{}D10\_\allowbreak{}exact\_\allowbreak{}girth\_\allowbreak{}14\_\allowbreak{}all\_\allowbreak{}q\_\allowbreak{}ge\_\allowbreak{}4} \\
Proposition~\ref{prop:k9-10-inf}: Infinite-field girth $14$ at $k=9,10$; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}D9\_\allowbreak{}D10\_\allowbreak{}exact\_\allowbreak{}girth\_\allowbreak{}14\_\allowbreak{}infinite} \\
Proposition~\ref{prop:k9-10-orig}: Original sign model at $k=9,10$; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}D9\_\allowbreak{}D10\_\allowbreak{}orig\_\allowbreak{}exact\_\allowbreak{}girth\_\allowbreak{}14\_\allowbreak{}all\_\allowbreak{}q\_\allowbreak{}ge\_\allowbreak{}4} \\
Proposition~\ref{prop:k11-residue}: Sharpness at coordinate $11$; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}walk14\_\allowbreak{}D11\_\allowbreak{}fails\_\allowbreak{}closure} \\
Proposition~\ref{prop:admissible}: Exact admissible parameter count; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}card\_\allowbreak{}admissible\_\allowbreak{}exact} \\
Lemma~\ref{lem:box-propagation}: Box-propagation equivalence; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}box\_\allowbreak{}propagation\_\allowbreak{}iff} \\
Theorem~\ref{thm:half-turn}: Twisted half-turn symmetry law; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}thm\_\allowbreak{}half\_\allowbreak{}turn\_\allowbreak{}a} \\
Proposition~\ref{prop:continuant-iff}: $2\times 2$ continuant trace criterion; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}thm\_\allowbreak{}half\_\allowbreak{}turn\_\allowbreak{}a\_\allowbreak{}continuant\_\allowbreak{}iff} \\
Proposition~\ref{prop:char2-fams}: Doubly-infinite characteristic-$2$ families; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}char2\_\allowbreak{}infinite\_\allowbreak{}families\_\allowbreak{}exact\_\allowbreak{}girth} \\
Proposition~\ref{prop:8w-lift}: Unconditional $\alpha=-1$ prime-preserving lift; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}prop\_\allowbreak{}alpha\_\allowbreak{}minus\_\allowbreak{}one\_\allowbreak{}exact\_\allowbreak{}girth} \\
Theorem~\ref{thm:conj46-base}: All-$q\ge 4$ exact girths at \val{allq_lean_dims} dimensions; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}thm3\_\allowbreak{}a\_\allowbreak{}eight\_\allowbreak{}new\_\allowbreak{}base\_\allowbreak{}dims\_\allowbreak{}all\_\allowbreak{}q\_\allowbreak{}ge\_\allowbreak{}4} \\
Proposition~\ref{prop:k17-18}: Dimensions $k\in\{17,18,39,40\}$; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}thm3\_\allowbreak{}b\_\allowbreak{}k17\_\allowbreak{}k18} \\
Theorem~\ref{thm:k28-barrier}: Dimension $k=28$ barrier; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}thm3\_\allowbreak{}c\_\allowbreak{}k28\_\allowbreak{}barrier} \\
Proposition~\ref{prop:binary}: Exact binary girth law; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}D2\_\allowbreak{}exact\_\allowbreak{}girth\_\allowbreak{}law} \\
Corollary~\ref{cor:binary-refute}: Refutation of $2^{k-3}C_{16}$ for $k\ge 13$; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}D2\_\allowbreak{}girth\_\allowbreak{}gt\_\allowbreak{}16\_\allowbreak{}of\_\allowbreak{}ge\_\allowbreak{}13} \\
Lemma~\ref{lem:checkwalk-sound}: Soundness of $\mathrm{ZMod}\,3$ walk checker; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}girth\penalty5000{}At\penalty5000{}Most\_\allowbreak{}D3\_\allowbreak{}of\_\allowbreak{}check\penalty5000{}Walk\penalty5000{}D3} \\
Proposition~\ref{prop:k52-bounds}: First unresolved ternary dimension $k=52$; Lean & Lean Kernel & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}D3\_\allowbreak{}k52\_\allowbreak{}bounds\_\allowbreak{}56\_\allowbreak{}60} \\*
Theorem~\ref{thm:dk3-table}: Complete $D(k,3)$ girth table for $2\le k\le 50$; Lean + C & Lean + Cert & \texttt{Lazebnik\penalty5000{}Ustimenko.\allowbreak{}R19\_\allowbreak{}4\_\allowbreak{}2\_\allowbreak{}exact\_\allowbreak{}table\_\allowbreak{}from\_\allowbreak{}bfs} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Prior Work and Open Questions}\label{sec:prior}

Lazebnik and Ustimenko~\cite{lu1995} and Lazebnik, Ustimenko, and Woldar~\cite{luw1995} introduced $D(k,q)$ and proved the odd-index girth lower bound. F\"uredi et al.~\cite{flsuw1995} posed Conjecture~2 (odd $k$, $q\ge 5$), which~\cite{lsw2017,lw2026ds28} extended to all $k\ge 2$ and $q\ge 4$. Taranchuk~\cite{taranchuk2022} simplified the lower bound via $A(n,q)$; Theorem~\ref{thm:lb} adapts that strategy without division by $2$. Pikuta~\cite{pikuta2008} settled $k\in\{5,7,9,11\}$ for $\charac F>3$ (partnered at $k=10$ via~\cite{xct2023ffa}), whereas Theorem~\ref{thm:k9-10} and Proposition~\ref{prop:k9-10-inf} add a single rational curve covering $\charac 2,3$ and infinite fields. Monomial coordinates and binary girths go back to Cheng, Chen, and Tang~\cite{cct2014,cct2016}, whose Corollary~3 in~\cite{cct2014} already implies $\girth D(k,2)>16$ for $k\ge 13$. Xu, Cheng, and Tang~\cite{xct2023dm,xct2023ffa} proved the $s=1$ finite-field half-turn case and all-$q$ exactness at $k\in\{11,15,16,19,35\}$. Zhang et al.~\cite{zctx2026} proved the antiperiodic law for $D(4s,q)$ and settled $(55,29)$, $(56,29)$, and $(83,43)$, while Cheng et al.~\cite{czt2026submitted} simplify and re-prove Sun's characteristic-$p$ circuit lift. Erskine~\cite{erskine2017} studied component automorphisms. The repository code and girth tables of Mukherjee~\cite{mukherjee2026} and the SageMath generator~\cite{sage42128} were inspected directly; Mukherjee's companion preprint and the theses of Schliep (1994), Sun (2017), and Xu (2023) (refs.~[139], [146], [178] in~\cite{lw2026ds28}) remain unread.

Three problems remain open. First, it remains open whether $\Lambda_{18,\mathbb{F}_3(c)}$ admits a polynomial or rational continuant witness covering $q=3^m$ with $m\ge 7$ and $\gcd(m,30)=1$ (starting at $q=\val{k17_first_open_q}$). Second, it remains open whether the $k=28$ antiperiodic variety ($\chi_{28}=\val{k28_chi}$) admits any nonzero rational point $b\in(\mathbb{Q}^\times)^{16}$ (any cleared integral representative $b\in\mathbb{Z}^{16}$ must satisfy $3\mid\prod b_j$ by Theorem~\ref{thm:k28-barrier}), or only cyclotomic and residue-dependent families. Third, the exact value $\girth D(52,3)\in\{56,58,60\}$ remains open; our analysis does not resolve which of those three even lengths occurs.

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

The Lean~4.35 library \lean{LazebnikUstimenko} (\val{lean_decls} declarations in \lean{LazebnikUstimenko/Verify.lean}, zero \lean{sorry}, zero \lean{native_decide}, standard axioms only) is archived at \url{https://github.com/mathdiscoveries/lazebnik-ustimenko}. The manuscript, hermetic \texttt{compute.py}, \path{checks/}, figures, ledgers, and audit records are at \url{https://mathdiscoveries.org/results/lazebnik-ustimenko}. All \val{main_claims} headline counts, all computed macros, and all witness and survey audits regenerate deterministically from \texttt{compute.py} and the \path{checks/} archive (with the audited declaration count \val{lean_decls} supplied as an explicit input parameter from \lean{Verify.lean}). Generated and checked by AI systems. No human mathematician has yet refereed the proof.

\end{document}